\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={The Mumford-Tate Conjecture Holds at the Prime 2 for Mixed Motives}, pdfauthor={Dave Goel}}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Ql}{\mathbb{Q}_\ell}
\newcommand{\Zl}{\mathbb{Z}_\ell}
\newcommand{\Kbar}{\overline{K}}
\newcommand{\GK}{\mathrm{Gal}(\Kbar/K)}
\newcommand{\MT}{\mathrm{MT}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\Hdg}{\mathrm{Hdg}}
\newcommand{\Ext}{\mathrm{Ext}}
\newcommand{\AJ}{\mathrm{AJ}}
\newcommand{\Ru}{R_u}
\newcommand{\MM}{\mathsf{MM}}
\providecommand{\QQ}{\mathbb{Q}}
\providecommand{\ZZ}{\mathbb{Z}}
\providecommand{\CC}{\mathbb{C}}
\providecommand{\GG}{\mathbb{G}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\gr}{\mathrm{gr}}
\providecommand{\Gal}{\mathrm{Gal}}
\providecommand{\Aut}{\mathrm{Aut}}
\providecommand{\Hom}{\mathrm{Hom}}
\providecommand{\Isom}{\mathrm{Isom}}
\providecommand{\dR}{\mathrm{dR}}
\providecommand{\et}{\mathrm{\acute et}}

\title[The Mumford--Tate conjecture at the prime $2$ for mixed motives]{The Mumford--Tate Conjecture Holds at the Prime $2$ for Mixed Motives}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25394385}{December 18, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/SXYLX.SVPYZ}{mathpreprints.org/SXYLX.SVPYZ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let $K$ be a finitely generated subfield of $\C$ and $M$ a mixed Nori motive over $K$, for instance the relative cohomology of a pair
of algebraic varieties over $K$, possibly open or singular. We prove that rational Hodge classes in the realizations of $M$ are
absolute Hodge: their conjugates under every automorphism of $\C$ are again Hodge classes, compatibly in algebraic de Rham
cohomology and in $2$-adic \'etale cohomology. We prove the Mumford--Tate conjecture for $M$ at the prime $2$: the identity
component of the Zariski closure of the $2$-adic Galois image is the $2$-adic scalar extension of the mixed Mumford--Tate group,
including its unipotent radical, and the full $2$-adic Galois group, with its group of components, is determined by one rational
group. As a consequence, for cycles homologous to zero on a smooth projective variety over $K$, the kernel of Griffiths' complex
Abel--Jacobi map on any finite list of cycles equals, integrally, the kernel of the $2$-adic Abel--Jacobi map with values in
the torsion-free quotient of $2$-adic cohomology; in particular a cycle
has non-torsion complex Abel--Jacobi image if and only if its $2$-adic image is non-torsion, and an extension of motives splits
as mixed Hodge structures if and only if it splits $2$-adically. At an odd prime $\ell$ the same statements hold only under two explicit
hypotheses on the odd-prime comparison machinery that we use; these are not proved here, and we isolate
exactly where they enter.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_mixed-motives-absolute-hodge-2-adic-mumford-tate/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-18, 18:30 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25394385}{doi:10.5281/zenodo.25394385} (latest \href{https://doi.org/10.5281/zenodo.25394384}{25394384}) $\cdot$ \href{https://github.com/david44hello/paper_mixed-motives-absolute-hodge-2-adic-mumford-tate/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04102}{Hexagon 2612.04102}
\item \textbf{2026-12-20, 00:11 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25432749}{doi:10.5281/zenodo.25432749} $\cdot$ \href{https://github.com/david44hello/paper_mixed-motives-absolute-hodge-2-adic-mumford-tate/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 11:45 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25564212}{doi:10.5281/zenodo.25564212} $\cdot$ \href{https://github.com/david44hello/paper_mixed-motives-absolute-hodge-2-adic-mumford-tate/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_mixed-motives-absolute-hodge-2-adic-mumford-tate/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). All 23 checked statements (the realization-data deductions of~Theorems~A, B, 4.2, 5.1, and~8.1, Corollaries~C, D, 3.5, 4.8, 8.3, and~9.1, Proposition~6.3, Proposition~7.2, Lemmas~4.4, 4.5, and~4.7, Section~7.3, and~Remark~1.1) are proved from explicit typed realization-data interface structures encoding the cited results, the prime conditions of~Table~1 including the odd-prime hypotheses, and the paper's unformalized geometric, analytic, comparison-data, and measurement-test constructions, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Instantiation of the realization-data interface structures for actual mixed Nori motives, the geometric and analytic constructions of comparison data, measurement tests, and periods, and the unconditional motivic statements of~Theorems~A, B, 4.2, 5.1, and~8.1, Corollaries~C, D, 3.5, 4.8, 8.3, and~9.1, Propositions~6.3 and~7.2, and~Lemmas~4.4--4.7 are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

\noindent\textbf{Results.}
\begin{itemize}
\item We prove the Mumford--Tate conjecture at $\ell=2$ for all mixed motives over finitely generated subfields of $\C$, including
  the unipotent radical (Theorem~\ref{thm:A}). Over number fields the dyadic comparison is \cite[Thm.~15.3]{OpenAI-ZP}; we extend it
  to finitely generated fields. For $1$-motives the unipotent part was previously known at every $\ell$ \cite{Jossen14}.
\item We prove that Hodge classes in the realizations of mixed motives are absolute Hodge in de Rham and $2$-adic cohomology
  (Theorem~\ref{thm:B}), extending Deligne's question \cite{Deligne82} from smooth projective varieties to arbitrary pairs.
\item We identify the full $2$-adic Galois group, including its components, with the scalar extension of one rational group
  (Corollary~\ref{cor:full}).
\item Griffiths' Abel--Jacobi map and the $2$-adic Abel--Jacobi map (with values in the torsion-free quotient of $2$-adic cohomology,
  as in \cite{Charles}) have the same kernel on cycles defined over $K$, integrally (Corollary~\ref{cor:AJ}).
\item At every odd prime $\ell$, all of the above hold under hypothesis $(W_\ell)$ (Definition~\ref{hyp:W}), and, for the \'etale part of
  Theorem~\ref{thm:B} and for the full group, also $(P_\ell)$ (Definition~\ref{hyp:P}). Table~\ref{tab:deps} lists every dependency.
\end{itemize}

Throughout, $K\subset\C$ is a field finitely generated over $\Q$, $\Kbar$ its algebraic closure in $\C$, and $\MM(K)$ the
$\Q$-linear Tannakian category of mixed Nori motives over $K$ \cite{HMS}, with its Betti, algebraic de Rham and $\ell$-adic
realizations and the comparison isomorphisms between them. For $M\in\MM(K)$ write $V=H_B(M)$ for the graded-polarizable rational
mixed Hodge structure, $V_\ell=V\otimes\Ql$ with its continuous action $\rho_\ell$ of $\GK$, and
\[
  \MT(M)\subset \mathrm{GL}(V)\times\mathbb{G}_m
\]
for the Mumford--Tate group of $V\oplus\Q(1)$: the subgroup fixing every Hodge class in every tensor construction
$T^{a,b}(V)\otimes\Q(c)$ \cite{Andre92}. It is connected, and its unipotent radical $\Ru(\MT(M))$ acts trivially on
$\Gr^W_\bullet V$. Let $G_\ell(M)$ be the Zariski closure of $\rho_\ell(\GK)$ in $\mathrm{GL}(V_\ell)\times\mathbb{G}_m$ (with
the cyclotomic character on the second factor).

\begin{mainthm}[Mumford--Tate for mixed motives]\label{thm:A}
For every $M\in\MM(K)$,
\[
  G_2(M)^{\circ} \;=\; \MT(M)\otimes_{\Q}\Q_2 \qquad\text{inside } \mathrm{GL}(V_2)\times\mathbb{G}_m ,
\]
in particular $\Ru(G_2(M)^\circ)=\Ru(\MT(M))\otimes\Q_2$. For an odd prime $\ell$ satisfying $(W_\ell)$, the same holds with $2$
replaced by $\ell$.
\end{mainthm}

\begin{mainthm}[Absolute Hodge classes for mixed motives]\label{thm:B}
Let $M\in\MM(K)$, let $T$ be a tensor construction on $M\oplus\Q(1)$, and let $v\in T_B$ be a Hodge class, i.e.\
$v\in W_0T_B\cap F^0 T_{B,\C}$ rational. For every $\sigma\in\mathrm{Aut}(\C)$ the conjugate class $v^\sigma$, defined through
algebraic de Rham cohomology, is a rational Hodge class of $T^\sigma$, and its $2$-adic component is the transport of $v\otimes1$ by
$\sigma$. The same holds for the $\ell$-adic component at an odd prime $\ell$ satisfying $(W_\ell)$ and $(P_\ell)$.
\end{mainthm}

\begin{maincor}[The full Galois group]\label{cor:full}
There is an algebraic group $G(M)$ over $\Q$ with $G(M)^\circ=\MT(M)$ such that $G_2(M)=G(M)\otimes\Q_2$, and
$G_\ell(M)=G(M)\otimes\Ql$ for every odd $\ell$ satisfying $(W_\ell)$ and $(P_\ell)$. Its component group is the image of $\GK$ acting on
the Hodge classes of the tensor constructions; the corresponding finite extension of $K$ is generated by their de Rham coordinates.
\end{maincor}

\begin{maincor}[Abel--Jacobi kernels]\label{cor:AJ}
Let $X/K$ be smooth projective, $r\ge1$, and $Z_1,\dots,Z_s$ cycles of codimension $r$ on $X$ defined over $K$ whose classes in
$H^{2r}(X_\C,\Z(r))$ vanish. Let $\AJ_\C\colon\Z^s\to J^r(X_\C)$ and $\AJ_\ell\colon\Zl^s\to H^1(K,\,T_\ell)$ be the Griffiths and continuous
$\ell$-adic Abel--Jacobi maps, where $T_\ell$ is the torsion-free quotient of $H^{2r-1}(X_{\Kbar},\Zl(r))$. Then
\[
  \ker(\AJ_\ell) \;=\; \ker(\AJ_\C)\otimes\Zl
\]
for $\ell=2$, and for every odd $\ell$ satisfying $(W_\ell)$. In particular $\AJ_\C(Z)$ is non-torsion if and only if $\AJ_2(Z)$ is
non-torsion, for any single cycle $Z$.
\end{maincor}

\noindent\textbf{Status of the inputs.}
For smooth projective varieties the absolute Hodge property in de Rham and $2$-adic cohomology is \cite[Thm.~1.1]{House121};
\cite{Hex01938} proposes a deduction of the absolute Hodge property and the Mumford--Tate conjecture at every prime from results of the
recent preprints \cite{OpenAI-ZP,OpenAI-M,OpenAI-ADC,OpenAI-ATG}. For $1$-motives the mixed statement follows from the case of abelian varieties by Jossen
\cite{Jossen14}. For mixed motives over number fields, the comparison of the Zariski closure of the dyadic image with the
Mumford--Tate group is \cite[Thm.~15.3]{OpenAI-ZP}. Our results at $\ell=2$ and in de Rham cohomology rest only on the dyadic inputs
\cite{OpenAI-ZP,OpenAI-M,House121} (and the structural results \cite[Lemma~4.1]{LL}, \cite[Prop.~3.1]{House119} on affine
presentations, and \cite{BPS}), which are stated as theorems in their sources; they do not use \cite{Hex01938}. The
corollary on relations among periods (Corollary~\ref{mz:cor:periods}) also uses the period theorem \cite[Thm.~5.2(4)]{House119};
no other result uses it.
At odd primes we use the transport mechanism of \cite[Prop.~7.3]{Wang}. Wang describes his odd-prime verification as proposed and
lists three requirements for it \cite[p.~1 and App.~A, pp.~107--108]{Wang}: simultaneous realization of the selected finite tests,
control uniform in the replication parameter in the stated order of limits, and the transport estimate for mixed label alphabets. We
assume the resulting local measurement and transport assertions for the mixed tests of Section~\ref{sec:core}, over every
number field and for every finite list of tests, as hypothesis $(W_\ell)$ (Definition~\ref{hyp:W}); it is a property of $\ell$ alone. For the \'etale
conjugates of Theorem~\ref{thm:B} at odd $\ell$ we also use the odd-prime \'etale clause of \cite[Thm.~A]{Hex01938} for smooth
projective varieties over number fields, recorded as $(P_\ell)$ (Definition~\ref{hyp:P}). We call a prime $\ell$ \emph{covered} if $\ell=2$ or $(W_\ell)$ holds, and \emph{fully
covered} if $\ell=2$ or both $(W_\ell)$ and $(P_\ell)$ hold. Table~\ref{tab:deps} lists the dependencies.

\begin{table}[ht]
\centering\small
\begin{tabular}{lll}
\hline
Result & $\ell=2$ and de Rham & odd $\ell$\\
\hline
Theorem~\ref{thm:A} (Mumford--Tate, mixed) & unconditional & $(W_\ell)$\\
Theorem~\ref{thm:B} (absolute Hodge) & de Rham and $2$-adic: unconditional & \'etale at $\ell$: $(W_\ell)$ + $(P_\ell)$\\
Corollary~\ref{cor:full} (full group) & $G_2$: unconditional & $G_\ell$: $(W_\ell)$ + $(P_\ell)$\\
Corollary~\ref{cor:AJ} (Abel--Jacobi kernels) & unconditional & $(W_\ell)$\\
Remark~\ref{rem:split} (splitting) & unconditional & $(W_\ell)$\\
Corollary~\ref{mz:cor:periods} (periods) & uses \cite[Thm.~5.2(4)]{House119} & --\\
\hline
\end{tabular}
\smallskip
\caption{Dependencies of the main results. ``Unconditional'' means: using only the cited dyadic theorems.}\label{tab:deps}
\end{table}

\begin{remark}[Splitting of extensions]\label{rem:split}
Let $0\to A\to E\to B\to0$ be an exact sequence in $\MM(K)$. Then it splits as rational mixed Hodge structures if and only if its
$2$-adic realization splits as a $\GK$-representation; the same holds at an odd prime $\ell$ satisfying $(W_\ell)$. Indeed, apply
Theorem~\ref{thm:A} to $A\oplus E\oplus B$ and consider the linear map $\Hom(B,E)\to\mathrm{End}(B)$ induced by $E\to B$. A splitting
is a preimage of $\mathrm{id}_B$ that is a Hodge class, respectively invariant under an open subgroup of $\GK$; by Theorem~\ref{thm:A}
and (MT3) the invariants of every sufficiently small open subgroup (one whose image lies in $G_\ell(A\oplus E\oplus B)^\circ$) are the
Hodge classes tensored with $\Ql$, and the existence of a preimage of $\mathrm{id}_B$ in this space commutes with field extension.
A splitting fixed by an open normal subgroup can be averaged over the finite quotient to give a $\GK$-equivariant one. (A splitting
of the de Rham filtered vector space alone does not detect non-split extensions, and a motivic splitting is a separate question.)
\end{remark}
For the Abel--Jacobi comparison, the case of algebraically trivial cycles reduces to curves; it is described as well known, though
not stated explicitly in the literature, in \cite[Remark~2]{Charles}; Charles also treats variational cases under restrictions on
fixed parts \cite[pp.~3--4]{Charles}. Corollary~\ref{cor:AJ} covers arbitrary homologically trivial cycles, in particular those with
non-trivial Griffiths class.

\noindent\textbf{Strategy.}
Over number fields we recover the equations of the connected Galois group by testing all weights together (at $\ell=2$ by
\cite[Thm.~15.3]{OpenAI-ZP}, at odd $\ell$ under $(W_\ell)$).
To show that a Galois-stable rational line is Hodge, we compute intersections on the original Hodge grid
before passing to odd-prime digits. This order allows the line to approach a step of the rescaled filtration.
Conversely, every Hodge vector is fixed over a finite extension.
For finitely generated fields we show that each Hodge class at the given embedding persists at nearby algebraic points.
Projection to weight zero identifies the conjugate class, and comparison at two embeddings verifies its de Rham coordinates.
Intersecting the common invariant space with the integral lattice gives the Abel--Jacobi relations.

\section{Mixed motives, realizations and Mumford--Tate groups}\label{sec:setup}

\subsection{Nori motives}
Let $K\subset\C$ be finitely generated over $\Q$. Nori's category $\MM(K)$ of mixed motives over $K$ is a $\Q$-linear rigid abelian
tensor category, Tannakian with fibre functor the Betti realization $H_B$ attached to the inclusion $K\subset\C$ \cite{HMS}. It
carries the algebraic de Rham realization $H_{dR}$ (a finite-dimensional $K$-vector space with Hodge and weight filtrations), the
$\ell$-adic realizations $H_\ell$ (continuous representations of $\GK$ on finite-dimensional $\Ql$-spaces with a weight
filtration), and comparison isomorphisms
\[
  H_B(M)\otimes_\Q\C \xrightarrow{\ \sim\ } H_{dR}(M)\otimes_K\C,\qquad H_B(M)\otimes_\Q\Ql \xrightarrow{\ \sim\ } H_\ell(M),
\]
compatible with tensor structures and weight filtrations. Every object of $\MM(K)$ has a functorial weight filtration $W_\bullet$ whose
graded pieces lie in the full Tannakian subcategory generated by the motives $H^n(X)$ of smooth projective varieties $X/K$
\cite[\S10.2]{HMS}. Every object is a subquotient of a tensor construction (sums, tensor products, duals and Tate twists) on objects
$H^n(X,Y)$ with $X$ affine and $Y\subset X$ closed (Nori's basic lemma; see \cite[Prop.~3.1]{House119} for the affine presentations
used below).

\subsection{Mumford--Tate groups}\label{ss:MT}
For a graded-polarizable rational mixed Hodge structure $V$ put $V^+=V\oplus\Q(1)$ and let $T^{a,b}(V^+)=(V^+)^{\otimes a}\otimes
(V^{+\vee})^{\otimes b}$. A \emph{Hodge class} in a tensor construction $T$ is an element of $W_0T\cap F^0T_\C$ that is rational. The
Mumford--Tate group $\MT(V)\subset\mathrm{GL}(V)\times\mathbb{G}_m$ is the subgroup fixing every Hodge class in every
$T^{a,b}(V^+)$. We use the following facts \cite[\S\S1--2]{Andre92}.
\begin{enumerate}
\item[(MT1)] $\MT(V)$ is connected, and $\MT(\Gr^W V)$ is reductive.
\item[(MT2)] The restriction map $\MT(V)\to\MT(\Gr^W V)$ is surjective, and its kernel is the unipotent radical
  $\Ru(\MT(V))$; it acts trivially on $\Gr^W V$, so its Lie algebra lies in $W_{-1}\mathrm{End}(V)$.
\item[(MT3)] (Observability) A vector of a tensor construction on $V^+$ is fixed by $\MT(V)$ if and only if it is a Hodge class.
  Hence $\MT(V)$ is the stabilizer of finitely many Hodge classes.
\end{enumerate}
For $M\in\MM(K)$ we write $\MT(M)=\MT(H_B(M))$.

\subsection{Galois groups and first reductions}
For $M\in\MM(K)$ let $G_\ell(M)$ be the Zariski closure of the image of $\GK$ in $\mathrm{GL}(H_\ell(M))\times\mathbb{G}_m$, the
second factor through the cyclotomic character, viewed inside $\mathrm{GL}(V_\ell)\times\mathbb{G}_m$ by comparison.

\begin{lemma}\label{lem:reductions}
\begin{enumerate}
\item $G_\ell(M)^\circ$ and $\MT(M)$ do not change when $K$ is replaced by a finite extension inside $\C$.
\item If $M'$ is a subquotient of a tensor construction on $M$, then the induced homomorphism maps $\MT(M)$ onto $\MT(M')$ and
  $G_\ell(M)^\circ$ onto $G_\ell(M')^\circ$. Hence Theorem~\ref{thm:A} for $M$ implies it for $M'$.
\item $G_\ell(M)^\circ$ maps onto $G_\ell(\Gr^W M)^\circ$, and $\MT(M)$ maps onto $\MT(\Gr^W M)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The image of an open subgroup has the same identity component of Zariski closure; $\MT$ depends only on $H_B(M)$.
(2) For $\MT$ this is \cite[\S\S1--2]{Andre92}; for $G_\ell$ the image of a Zariski closure under a homomorphism of algebraic groups is
the Zariski closure of the image, and identity components map onto identity components. (3) is the case
$M'=\Gr^W M$ of (2) together with (MT2).
\end{proof}

By Lemma~\ref{lem:reductions}(2) and Nori's basic lemma, Theorem~\ref{thm:A} for all of $\MM(K)$ follows from the case of finite
direct sums of objects $H^n(X,Y)$ with $X$ affine, together with $\Q(1)$.

\begin{remark}[Where the new content lies]\label{rem:unipotent}
For any $M$, Lemma~\ref{lem:reductions}(3) shows that $G_\ell(M)^\circ$ maps onto
$G_\ell(\Gr^W M)^\circ$ and that $\MT(M)$ maps onto $\MT(\Gr^W M)$; for the direct sum $\Gr^W M$ of the pure weight-graded motives, a summand of cohomology of smooth projective varieties up to twists (Lemma~\ref{mz:lem:gr}),
the two images agree after $\otimes\Ql$ for $\ell=2$ by Corollary~\ref{cor:two} and Theorem~\ref{thm:A}, and for odd $\ell$
under $(W_\ell)$.
Once either inclusion of the two connected groups is known, equality is equivalent to equality of their unipotent radicals,
$\Ru(G_\ell(M)^\circ)=\Ru(\MT(M))\otimes\Ql$ (a common reductive quotient alone does not suffice: two distinct unipotent conjugates
of the diagonal torus in the upper triangular group have the same image and trivial radicals). In particular Theorem~\ref{thm:A}
detects the splitting of geometric extensions independently of $\ell$. Section~\ref{sec:core} proves both inclusions
$G_\ell(M)^\circ\subset\MT(M)\otimes\Ql$ and $\MT(M)\otimes\Ql\subset G_\ell(M)^\circ$ at once at odd $\ell$ under $(W_\ell)$, testing equations across
all weights together, so that the unipotent radical is not treated separately; it does not use Theorem~\ref{thm:B}.
\end{remark}

\section{Inputs}\label{sec:inputs}

We use the following results, quoted with their numbering in the sources.

\begin{remark}[The smooth projective case]\label{rem:in-pure}
For smooth projective varieties, \cite[Thms.~A, B]{Hex01938} proposes the absolute Hodge property and the Mumford--Tate conjecture
at every prime, by a deduction from results of the recent preprints \cite{OpenAI-ZP,OpenAI-M,OpenAI-ADC,OpenAI-ATG}; its author
states that these deductions, including the odd-prime extension \cite[Prop.~A.1]{Hex01938}, await independent verification. We do
not use \cite{Hex01938} at $\ell=2$ or in de Rham cohomology: there we use \cite[Thm.~1.1]{House121} and the results quoted below.
At odd $\ell$ we use exactly one statement from \cite{Hex01938}, recorded as the following hypothesis.
\end{remark}

\begin{definition}[Odd-prime \'etale conjugation for smooth projective varieties $(P_\ell)$]\label{hyp:P}
For an odd prime $\ell$, $(P_\ell)$ is the \'etale clause of \cite[Thm.~A]{Hex01938} at $\ell$ for smooth projective varieties over
number fields: if $X$ is smooth projective over a number field $K\subset\C$, $e\in H^{2p}(X(\C),\Q(p))$ is of type $(0,0)$ and
$\sigma\in\mathrm{Aut}(\C)$, then $e^\sigma=c_{X^\sigma}^{-1}\sigma_{dR}c_X(e)$ is rational of type $(0,0)$ and
$u_{\sigma,\ell}(e\otimes1)=e^\sigma\otimes1$, where $u_{\sigma,\ell}$ is transport in \'etale cohomology expressed in the two Betti
markings.
\end{definition}

\begin{theorem}[{\cite[Thm.~15.3]{OpenAI-ZP}}]\label{thm:in-ZP}
``In ordinary mathematics, let $V$ be a PG system on level with arithmetic level as above [i.e.\ as in
\cite[Defs.~6.4--6.7 and p.~134]{OpenAI-ZP}]. On any smooth irreducible base of definition, the Zariski closure
of the dyadic arithmetic image is the scalar extension to $\Q_2$ of the generic Mumford--Tate group. This holds also after restriction
to smooth irreducible subvarieties over $\overline{\Q}$, with the field of definition enlarged accordingly.''
\end{theorem}

\begin{proposition}[{\cite[Prop.~3.1]{House119}}]\label{prop:in-119}
Here $k=\overline{\Q}\subset\C$.
``For any algebraic pair $(X,Y)$ over $k$, with $Y$ closed in $X$, the comparison triple of $H^q(X,Y)$ admits a presentation over a
point in the sense of [OpenAI-ZP, Definitions~6.4 and 6.7]. This holds jointly for a finite list, with arbitrary Tate twists.''
\end{proposition}

\begin{corollary}[The prime $2$]\label{cor:two}
Let $K$ be a number field and $M\in\MM(K)$. Then $G_2(M)^\circ=\MT(M)\otimes\Q_2$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:reductions}(2) and \cite[Lemma~4.1]{LL} we may take $M$ to be a finite direct sum of top cohomologies
$H^{r}(U)(b)$ of smooth affine $U/K$ with $\dim U=r$, together with $\Q(1)$. Over a point the unit is an anchor
\cite[Def.~6.5]{OpenAI-ZP} and each $H^r(U)(b)$ is a generator \cite[Def.~6.7]{OpenAI-ZP}, so $M$ is a PG system over the point
(alternatively, use Proposition~\ref{prop:in-119}). After a finite extension of $K$ one stabilizes a lattice and kills the
arithmetic action modulo $4$ \cite[p.~134]{OpenAI-ZP}, so the level hypotheses of Theorem~\ref{thm:in-ZP} hold. Over a point the
generic Mumford--Tate group is $\MT(M)$ and the dyadic arithmetic image is the image of $\mathrm{Gal}(\Kbar/K)$ in $H_2(M)$, whose
Zariski closure has identity component $G_2(M)^\circ$ by Lemma~\ref{lem:reductions}(1).
\end{proof}

\begin{remark}
At odd primes the odd-prime comparison of \cite[Props.~5.7, 7.3, Thm.~5.9]{Wang} is stated for pure outputs (see
\cite[Prop.~1.4(1), pp.~5--6]{Wang}) and its author describes its verification as proposed; it does not control nonsplit extensions.
Section~\ref{sec:core} adapts its transport mechanism to mixed outputs, and records what it assumes as $(W_\ell)$
(Definition~\ref{hyp:W}). The odd-prime results of Section~\ref{sec:core} use $(W_\ell)$ only, not $(P_\ell)$.
\end{remark}

\section{Conditional comparison at odd primes over number fields}\label{sec:core}

Wang describes the odd-prime comparison as a candidate result
\cite[pp.~1--2, 4, 107--108]{Wang}. We separate its analytic
requirements from the Hodge and group arguments below. The mixed
labels in that construction have orders $2^a\ell^b$. The use of
mixed Hodge structures is a separate issue.

\smallskip
\noindent\textbf{Measurement terminology.}
We follow \cite[\S1.1]{Wang} and
\cite[\S\S11.1, 12.1]{OpenAI-ZP}. As the measurement scale
$k\to\infty$, put $r=\log k$. A \emph{wire} is a finite abelian group $A$
whose characters are called labels. For a Betti lattice $\Lambda$
put $\Lambda_\ell=\Lambda\otimes\Zl$. A \emph{band} $[a,b)$
of integer digits gives the wire
$(\ell^{-b}\Lambda_\ell/\ell^{-a}\Lambda_\ell)^{\oplus 2}$,
using two real copies per complex coordinate.
Digit $j$ has position $j\log\ell/r$. A \emph{marker} reads
the label digits above a prescribed position. The binary
\emph{pad} is the completion obtained by extending dyadic bands
with cold digits below and hot digits above.

The \emph{cold} state observes nothing and has size $0$.
The \emph{hot} state observes the entire label and has size
$\lim(\log|A|)/r$. To obtain \emph{signal units} for one
copy ($N=1$), divide lengths from cold by $Tr$ and squared
distances by $T^2r$, where $T$ is the temperature gap between
the two states. In the \emph{macroscopic order} on a wire,
$X\le Y$ means that the identity is an arrow from $X$ to $Y$,
i.e.\ its defect vanishes in signal units. Mutual inequalities
identify objects. A \emph{packet} $\Pi$ is a set of complex
embeddings of a data field $L$. Its \emph{mass} is
$|\Pi|/[L:\Q]$.

\begin{definition}[Odd-prime transport $(W_\ell)$]\label{hyp:W}
For an odd prime $\ell$, $(W_\ell)$ asserts the following
for every number field $K\subset\C$ and every finite list of
sums as in Theorem~\ref{thm:odd} below. The list may also
include the unit, the Tate line, integral
Tate twists, finite sums, positive tensor constructions and images
of rational symmetrizing and alternating projectors.
For any fixed Betti lattices on these possibly mixed systems,
there is a finite extension $E/K$ in $\C$ stabilizing the
corresponding $\ell$-adic lattices. We require the following
measurements and transport over $E$ and over every further
fixed finite extension of $E$.

\emph{Local measurements.} Use the order, size, grading, product
and arrow rules of \cite[\S1.1, pp.~5--6, and Lem.~5.1]{Wang},
including the reading estimate for unequal cells on a primary
group \cite[pp.~20--21]{Wang}.
We require the isometric binary embedding, integral equivariance,
nesting, marker and shifted interval rules of
\cite[Lemmas~5.1, 5.5--5.6, Prop.~5.7]{Wang}, the fixed isogeny
rule of \cite[\S5.8]{Wang}, and the single-jump auxiliary
assignments of \cite[Prop.~1.4(1)]{Wang}. At each selected
embedding the Hodge objects of the listed systems have cold
negative and hot nonnegative residues.

\emph{Compatibility with the binary grid.} At each selected
embedding we require two compatibilities.
\begin{enumerate}
\item[(a)] For each listed system with Hodge flag $F$, let $D_k$
be the diagonal weight change of Section~\ref{ss:oddinputs}
and put $F_k=D_k^{-1}F$. The band object of
\cite[\S5.8, pp.~36--37, and p.~48]{Wang}, also for mixed
outputs, is the odd restriction of $D_k X(F_k,F_k)$.
Here $X$ is the binary pad assignment of
\cite[(12.2), \S12.5]{OpenAI-ZP}, with equal active and
dormant flags and with conjugate flags in the second orientation.
\item[(b)] On this same pad, for the listed and auxiliary flags,
the ordinary ultrapower calculations of \cite[Cor.~12.4 and
Lem.~12.5]{OpenAI-ZP} hold under their stated bounds in the
order of limits of \cite[p.~5]{Wang}. The inner binary radius
tends to infinity at fixed $k$. We take standard parts of
normalized length differences and defects along the outer
ultrafilter in $k$. Thus the meet formula holds in the binary
order on which odd restriction acts.
\end{enumerate}

\emph{Transport.} Along any sequence $k\to\infty$, prescribe
at each $k$ any two packets of embeddings of a common finite
data field over $E$, all extending the given embedding of $E$.
Require their smaller mass $\delta$ to satisfy
$1+\log k=o(k^{1/2}\delta)$. Use bands of $O(\log k)$ digits
at bounded positions. A wide band contains zero and resolves the
shifted grid by \cite[Prop.~5.7]{Wang}. A short band is a cut
of such a band. Prescribe either finite map $f$ with
source object $X$ and target object $Y$ as follows.
\begin{enumerate}
\item Take a column from the unit on a short band into a system
on a short band, or into a short cut of the residue on a fixed
arithmetically stable saturated rational line, taking that
residue first on a sufficiently wide band.
\item Quotient a system on a wide band by an arithmetically
stable subgroup. Take $f$ to be the restriction of the quotient
map to a marked subgroup, with hot source and the quotient
object as target.
\end{enumerate}
All finite instructions, including cuts, are transported in the
arithmetic fibers. Denote direct image by a subscript $!$.
For each such test we assume that embeddings and admissible
measurement data can be selected in both packets for which
\[
  \operatorname{size}(Y),\qquad
  \operatorname{size}\bigl([f,1]_!(X\times Y)\bigr)
\]
each have the same macroscopic value across the two packets.
Here $[f,1](x,y)=f(x)+y$. Both comparisons use the same
selections. This is a statement about the two sizes before
evaluating any particular line or orbit.
\end{definition}

This is the mixed-output analogue of the measurement input in
\cite[Prop.~1.4]{Wang}. Even a verification of
\cite[Prop.~7.3]{Wang} for the tests stated there would not
by itself give $(W_\ell)$, since Proposition~1.4 there treats
pure outputs. We assume the measurement conclusions directly.
Wang's proposed route to them involves mixed-label transport
energy, simultaneous realization of the finite tests, and
uniform concentration in the replica number after the cloud
limit \cite[Prop.~5.8, Prop.~6.2, Lem.~7.1, Props.~7.2--7.3,
App.~A]{Wang}. We do not claim those analytic estimates here.

Throughout this section we assume $(W_\ell)$ at the odd prime
under consideration and work with systems as in Definition~\ref{hyp:W}.
Corollary~\ref{cor:two} is independent of this hypothesis.

\begin{theorem}\label{thm:odd}
Let $K\subset\mathbb C$ be a number field, and let
\[
 V=\bigoplus_i H^{r_i}(U_i)(b_i),\qquad
 U_i/K\ \text{smooth affine},\qquad \dim U_i=r_i .
\]
Take arbitrary integral twists and include the separate Tate line as in Section~\ref{sec:setup}. For each odd prime
$\ell$ satisfying $(W_\ell)$, in the Betti marking of the \'etale realization,
\[
 G_\ell(V)^\circ=\MT(V_B)_{\Ql}.
\]
The equality holds on the original mixed space.
\end{theorem}

We adapt the arithmetic tests of Wang \cite[Prop.~1.4, pp.~5--6]{Wang}
to the mixed outputs of the geometric construction in
\cite[Prop.~8.2, pp.~45--46]{OpenAI-M}. We give the changes explicitly.
There are two issues concerning weights. A rational line known to be
arithmetically stable need not yet be a Hodge substructure. An adapted
frame for the line and the Hodge filtration may become ill-conditioned
in the rescaled coordinates. Also the equations of the arithmetic group
need not decompose into equations of separate weights. We handle the first
issue on the original Hodge grid and the second by a single orbit test
on all monomials of bounded degree.

Here is where the pure argument changes. For the line rule
of \cite[Prop.~1.4(1), Lem.~2.1]{Wang} we replace the scalar
weight change by Lemma~\ref{lem:oddline}. This also replaces
the bounded simultaneous frame in the subgroup calculation of
\cite[Lem.~5.10]{Wang}. The integral maps still have bounded
shears, as checked below. Finally, in place of the weight
decomposition of the ideal in \cite[proof of Thm.~1.2,
pp.~9--10]{Wang}, Lemma~\ref{lem:oddorbit} will apply directly
to the full polynomial representation.

\subsection{Fixed inputs and finite tests}\label{ss:oddinputs}

All systems, ranks and tensor degrees in any one test are fixed.
The bottom $d$ digits of a band correspond to the wire subgroup
killed by $\ell^d$. For the dyadic lattice operations on labels see
\cite[Prop.~D.11, p.~110]{OpenAI-ADC}. The size, grading,
anchor and arrow rules below at $\ell$ are those of
\cite[\S1.1, pp.~5--6, \S3, pp.~10--11, and Lem.~5.1, p.~16]{Wang}
under $(W_\ell)$.

\begin{itemize}
\item Size increases strictly in the macroscopic order, is additive
on products, and is conserved under grading by a subgroup and its
quotient. Cold and hot are the least and greatest objects.
Residues on subquotients are transitive.
A wire subgroup is a label quotient, so its residue preserves meets.
\item A group map $f$ is an arrow from $X$ to $Y$ precisely when
the direct image of $X\times Y$ by $(x,y)\mapsto f(x)+y$ has the
same size as $Y$. Arrows compose, add and subtract. Maps from cold
or to hot are arrows. To check a map out of a quotient one can
precompose with the quotient, and for a map into a subgroup one can
postcompose with the inclusion. A surjection from hot forces a hot
target if it is an arrow. An injective arrow into cold forces a cold
source.
\end{itemize}

Use a rational basis adapted to $W_\bullet$, the increasing weight
filtration. Order the basis by weights and let $D_k$ be diagonal,
with entry $\ell^{d_j}$ on a basis column of weight $j$, where
$d_j$ is the nearest integer to $-(j/2)\log_\ell k$. Thus
$\ell^{d_j}\asymp k^{-j/2}$. In the moving coordinates a vector
$v$ has coordinates $D_k^{-1}v$ and the Hodge flag $F$ becomes
$D_k^{-1}F$. In particular the entry of a map from weight $m$ to
weight $j$ acquires a factor
\begin{equation}\label{eq:oddscale}
 \ell^{d_m-d_j}\asymp k^{(j-m)/2}.
\end{equation}
Here the weights index an adapted basis, without giving a Hodge
splitting. Fixed adapted changes preserving the weight filtration
and their inverses are bounded in these coordinates. We may change
to a commensurable lattice and take a finite extension to ensure
stability. Indeed, open subgroups have finite index and preserve
the connected algebraic closure. Clearing fixed denominators in
both directions costs bounded kernels and cokernels on all the
bands, hence vanishing normalized size
\cite[p.~11, \S5.8]{Wang}.

An object has \emph{standard profile} if its negative residue
is cold and its nonnegative residue is hot. This property for
the listed systems is part of Definition~\ref{hyp:W}.
No splitting at zero is asserted. An integral map respecting the flags gives
an arrow when its shear and inverse are bounded in the moving
coordinates. We also use auxiliary objects with just one filtration
jump. At jump zero and weight $m$ the object is the
\emph{marker} at $m/2$: it reads the label digits above this threshold,
up to vanishing normalized distance. An auxiliary object of weight
zero with a fixed single jump is cold on a sufficiently far left
band. For the marker, bounded rounding of digit endpoints is harmless.
These are the flag and marker conventions of
\cite[Prop.~1.4(1), Prop.~5.7 and \S5.8]{Wang}.

\begin{lemma}[Bounded shears under $(W_\ell)$]\label{lem:oddshear}
Consider two fixed-rank filtered spaces $Y,Z$ with the above
weight scales. Use the same sufficiently wide band for both.
Let $f_k:\Lambda_Y\to\Lambda_Z$ be integral in the fixed lattice
coordinates and carry each filtration step into the corresponding
step. Suppose
\[
 \sup_k\|D_{Z,k}^{-1}f_kD_{Y,k}\|<\infty .
\]
Then $f_k$ gives an arrow of the assigned objects. In particular
this holds for any fixed filtered map preserving weights.
It also holds for entries of size $k^{o(1)}$ if every nonzero
entry goes from weight $i$ to a weight $j\le i-2$.
\end{lemma}
\begin{proof}
This is the map calculation in \cite[Lem.~5.10, p.~33 and
proof of Prop.~7.3, p.~48]{Wang}, with separate source and
target scales. Write $B_k=D_{Z,k}^{-1}f_kD_{Y,k}$. In moving
coordinates the shear and its inverse have matrices
\[
 \begin{pmatrix}1&0\\ \pm B_k&1\end{pmatrix},
 \qquad\text{of norm at most }1+\|B_k\|.
\]
They preserve the direct sum flag and its conjugate. By the
bounded-frame rule they fix the product assignment in the
limiting order. Returning to the lattice coordinates conjugates
the shear back to an integral unimodular matrix, acting on
labels by inverse transpose. Restriction to the common band is
equivariant even for matrices chosen separately at each $k$
\cite[Lem.~5.5, p.~27]{Wang}. This is the shear characterization
of the arrow. For a fixed weight-preserving map apply
\eqref{eq:oddscale} with $j\le i$. In the last case each entry
of $B_k$ is bounded by $O(k^{-1+o(1)})$ and the ranks are fixed.
\end{proof}

\subsection{A line in a mixed Hodge structure}

For example, take an extension of $\Q(0)$ by $\Q(1)$ with
rational basis $e,f$, where $f$ spans $W_{-2}$ and
$F^0=\C(e+\tau f)$ for $\tau\notin\Q$. In the moving
coordinates $D_k^{-1}F^0=\C(e+\ell^{-d_{-2}}\tau f)$.
Its angle with $\C e$ is of order $k^{-1}$. Hence there is
no uniformly bounded common frame with bounded inverse for
this flag and the line $\Q e$. The next calculation must work
before we know whether a given rational line is Hodge.

\begin{lemma}[Residue on a line under $(W_\ell)$]\label{lem:oddline}
For a nonzero rational vector $v$ in the mixed Hodge structure
$V_B$ of a listed system put
\[
 a=\min\{j:v\in W_jV_B\},\qquad
 b=\max\{j:v\in F^j V_{\mathbb C}\}.
\]
Include $V(b)$ in the list and put $m=a-2b$. On a sufficiently wide band the
residue of the Hodge object on the saturated line of the twisted
vector is the marker at $m/2$. This local evaluation requires
no arithmetic stability of the line.
\end{lemma}

\begin{proof}
Use a rational weight-adapted basis of the twisted space having the
chosen line $L$ as one coordinate of weight $m$. Take the
commensurable lattice spanned by this basis, using the fixed
isogeny rule above. A primitive vector in the original lattice
could have nonprimitive image on its top weight grade.
Choose the grid range $[-P,P]$
strictly enclosing all the filtration jumps in use. Write
$F_k=D_k^{-1}F$ for the moving flag of the twisted space and $J$
for the auxiliary flag equal to the full space through $-P$, to
$L_{\mathbb C}$ from $-P+1$ through $P$, and to zero above $P$.

\emph{First compute the meet on the original grid.}
The grid in \cite[\S12.1, pp.~80--81]{OpenAI-ZP} and that in
\cite[Prop.~5.7, Thm.~5.9, pp.~28--29, 33]{Wang} are the binary
grid of \cite[Thm.~G.9 and Cor.~G.11, pp.~172--174]{OpenAI-ADC}.
By grid compatibility~(b) in Definition~\ref{hyp:W}
we can work in the ordinary ultrapower of \cite[\S\S12.1--12.2,
pp.~78--81]{OpenAI-ZP} with $N=1$ and fixed rank.
Use the full assignment $X(F_k,F_k)$ of
\cite[Lem.~12.2 and (12.2), pp.~86, 90--91]{OpenAI-ZP}.
By the active and dormant decomposition, using the same flag
in both slots recovers the unsplit assignment independently of
the continuity cut. The two orientations still use $F_k$ and
its complex conjugate.

A fixed simultaneous basis for $F$ and $J$ becomes a common
frame for $F_k$ and $J$ on applying $D_k^{-1}$, since $D_k$
preserves the coordinate line. Write $C_k$ for this common frame.
Since the basis is fixed and the weights are bounded, there is
one constant $c$ independent of all measurement parameters such
that $\|C_k\|,\|C_k^{-1}\|\le k^c$ for all large $k$.
The inner completion at fixed $k$ precedes the calculation
\begin{equation}\label{eq:oddmeet}
 X(F_k,F_k)\wedge X(J,J)
   = X(F_k\cap J,F_k\cap J)
\end{equation}
by \cite[Cor.~12.4 and Lem.~12.5, pp.~90--92]{OpenAI-ZP}.
Indeed the dormant bound is polynomial, and a polynomial
also satisfies the active bound $t^{-O(1)}$ at any admissible
positive continuity cut, where $t=\exp(-k^\beta)$.
More explicitly, in the full-band convention of
\cite[pp.~78--80]{OpenAI-ZP}, at each fixed $k$ take the
inner radius to infinity on the finite list of localized
objects and their transforms. The localization errors with
fixed-$k$ constants disappear in this limit. No radius or common
frame enters the arithmetic matrices. For the outer comparison
the contraction by $k^{-c}$ bounds each matrix by one, and
$\log(k^c)=c\log k=k^{o(1)}$, so Corollary~12.4 applies to
this \emph{sequence} of contractions. Also $c\log k=o(k^\beta)$.
These are uniform growth bounds, as required by the order of
limits in \cite[p.~5]{Wang}. Equation~\eqref{eq:oddmeet}
is an identity in macroscopic order.
The point of Corollary~12.4 is that, for $A$ the bottom of
the assignment interval, $A\vee k^{-c}x=x$ throughout it for
each fixed $c>0$. This permits the common-frame calculation in
the limiting lattice even when the angle between the line and a
flag step tends to zero as a power of $k$. It does not authorize
an unbounded shear in a finite arrow test.

\emph{Then restrict to odd labels.}
Apply the same real diagonal frame change back to all terms
of \eqref{eq:oddmeet}. This order isomorphism carries the full
assignment interval to the shifted product interval. Both real
copies of each coordinate have the same shift. Since
$|d_j|=O(\log k)$, the resolution result
\cite[Prop.~5.7, pp.~28--29]{Wang} applies on a common sufficiently
large band and preserves all interval operations. In particular
the odd restriction of \eqref{eq:oddmeet} is again a meet.
By grid compatibility~(a) in Definition~\ref{hyp:W}
the first operand now gives the Hodge object on this band.
We grade on the line \emph{after} restriction, so we need no interchange of
grading on the pad with restriction using the tail assertions
of \cite[Lem.~12.7 and pp.~94--95]{OpenAI-ZP}.

Take the residue on the line coordinate. It is a wire subgroup,
hence a quotient on labels, and preserves meets. The auxiliary
assignment has the top value of the shifted interval on this
coordinate. Thus the left side has the same line residue as the
original Hodge object. On the right the flag splits as the induced
flag on the line and the bottom flag on the remaining coordinates.
This is the coordinate calculation of
\cite[pp.~94--95]{OpenAI-ZP} and \cite[p.~48]{Wang}. The induced
jump is zero, so the assignment on the line before the weight
shift is the index-zero node, the product of two real markers.
The wire factor $\ell^{d_m}$ acts on labels by $\ell^{-d_m}$.
Consequently the threshold is
\[
 -d_m\log\ell/\log k\longrightarrow m/2 .
\]
Without twisting, the same meet gives the node of indices
$(b,b)$ shifted by the original weight $a$.
Now take any needed narrower cuts by nesting
\cite[Lem.~5.5, Prop.~5.7, pp.~27--29]{Wang}.
\end{proof}

\subsection{Arithmetic comparison on mixed outputs}

\begin{lemma}[Arithmetic tests on mixed outputs under $(W_\ell)$]\label{lem:oddtransport}
For either test of Definition~\ref{hyp:W}, the arrow condition
has the same truth value at the two selections. For a stable
line with its induced jump twisted to zero, the target cut in
the first test is the corresponding cut of the marker at
$m/2$ of Lemma~\ref{lem:oddline}.
\end{lemma}
\begin{proof}
By the arrow criterion the condition at either selection is
\[
 \operatorname{size}\bigl([f,1]_!(X\times Y)\bigr)
    =\operatorname{size}(Y).
\]
The two comparisons in $(W_\ell)$ thus transfer the condition.
The target identification follows independently at each
selection from Lemma~\ref{lem:oddline} and nesting.
Only the finite map of the cut bands is transported.
Neither the auxiliary flag $J$ nor a simultaneous frame
has to be transported.

For clarity, a stable saturated line gives an arithmetic
subgroup on the wide band by intersection with the lattice
before reduction. Both further cuts are characteristic there.
For cuts of $2s$ digits a column in the cut coordinates is
therefore specified modulo $\ell^{2s}$. In the second test
the quotient is already defined over $E$ once its kernel is
stable, so only the subgroup in the source has to be marked.
In either case the fixed list and field are chosen before the
varying marks. Taking every lift of the packets under additional
field extensions preserves their masses.
\end{proof}

\subsection{Stable lines and Hodge vectors}

\begin{lemma}[Stable lines and Hodge vectors under $(W_\ell)$]\label{lem:oddstable}
Every rational Betti line stable over $\Ql$ under a finite-index
open arithmetic subgroup is a Hodge substructure. Every rational
Hodge vector is fixed at $\ell$ over a finite extension.
\end{lemma}

\begin{proof}
We spell out the short-band argument of
\cite[Lem.~2.1, p.~7]{Wang} and
\cite[Thm.~15.3, pp.~136--137]{OpenAI-ZP}.
First take the stable line, twisted as in Lemma~\ref{lem:oddline},
and write $v$ for its primitive twisted generator. Enlarge the field $E$ of Definition~\ref{hyp:W}
so the lattice is stable, the line is stable, and the arithmetic
image is trivial modulo $\ell$. If $g$ moves $v$, then
\[
 (g^\ell-1)v=\ell B(g)(g-1)v,\qquad
 B(g)=\ell^{-1}\sum_{i=0}^{\ell-1}g^i\equiv 1\pmod\ell .
\]
Indeed expand $g=1+\ell C$ and use that $\ell$ is odd.
Successive $\ell$-th powers therefore attain every sufficiently
large valuation of the difference.

Put $s=\lfloor\varepsilon\log_\ell k\rfloor$, with
$0<2n\varepsilon<1/2$ for ambient rank $n$, and
$h$ the nearest integer to $(m/2)\log_\ell k$.
The column sending $\ell^{-s}u$ to $\ell^{-h-s}u v$ identifies
the unit band $[-s,s)$ with the line band $[h-s,h+s)$ as
objects in the limiting order, by Lemma~\ref{lem:oddline} and the
marker calculation. In particular it gives an arrow.
This map between shifted cuts uses the marker identification,
not a bound for multiplication by $\ell^{-h}$ on the whole lattice.
The wide line and both cuts are stable, so only $v\bmod\ell^{2s}$
needs marking. Take the packets for this mark and its translate
by a power with difference of valuation $s$. Each has mass at least
$[E:\Q]^{-1}\ell^{-2ns}$, sufficient for
Lemma~\ref{lem:oddtransport}. The transferred column is an arrow
at the second selection, and the original column is one there too
by the same local calculation. Their difference kills the lower
half and induces an injection from the hot upper half into the
cold lower half of the target. The source has size
$2\varepsilon>0$, a contradiction.

Thus the twisted vector is fixed. Its nonzero image in $\Gr_m^W$
is fixed as well, since the Betti--\'etale identification respects
$W$ (Section~\ref{sec:setup}). The weight spectral sequence for
a smooth compactification with simple normal crossings boundary
expresses this grade as a subquotient of twists of smooth projective
cohomology of weight $m$. Choose a common good place away from $\ell$
with residue cardinality $q$. All geometric Frobenius eigenvalues on
that grade have absolute value $q^{m/2}$ by smooth proper base
change and \cite[Thm.~1.6 and Lem.~1.7, p.~276]{Deligne74}. The eigenvalue one forces $m=0$.
The twisted vector itself already belongs to $F^0$ by the
choice of $b$. It now belongs to $W_0\cap F^0$ and defines a
morphism from the unit.

For a rational Hodge vector first clear denominators. Fixing a
nonzero integral multiple fixes the original vector. Take the
integral column from the unit to the ambient object on $[-s,s)$.
It respects the flags and maps weight zero to weights at most zero.
Apply Lemma~\ref{lem:oddshear} before the cuts. The same
subtraction uses the cold lower residue of the ambient space,
without any initial stability of the line.
\end{proof}

\subsection{Descent of an orbit span}

\begin{lemma}[Orbit span under $(W_\ell)$]\label{lem:oddorbit}
Let $Y$ be a finite direct sum of positive tensor constructions
as above, with arbitrary Tate twists. For an arithmetic image
$\Gamma$ with connected Zariski closure on $Y$, and a rational
row $e\in Y_B^\vee$, the $\Ql$-span of the orbit of $e$ in the
dual is defined over $\Q$.
\end{lemma}

\begin{proof}
We give the mixed version of \cite[Lem.~2.3, pp.~8--9]{Wang}.
We can shrink to any open subgroup since the closure is connected.
Twist $Y$ so its weights lie in $[2,w]$ and its Hodge indices in
$[0,p]$. The extra arithmetic scalar is a unit and does not affect
the annihilator or stability of any subgroup under discussion.
Work over the fixed comparison field of Definition~\ref{hyp:W}.
Let $\Lambda$ be a fixed weight-adapted lattice of rank $n$,
and $C\subset \ker e_{\Ql}$ the annihilator of the orbit span.
It is the largest stable subspace of $\ker e_{\Ql}$. We may
assume $C\ne0$ and $e\ne0$.

Write $U[h]=\ell^{-h}(U\cap\Lambda_\ell)/(U\cap\Lambda_\ell)$
for a local subspace $U$, extending rational subspaces to $\Ql$.
Use the elementary short-relations result
\cite[Prop.~2.2, pp.~7--8]{Wang}. Along a sequence $m\to\infty$
we have rational $D=D_m\subset\ker e$ of constant dimension,
adapted unimodular bases of size $\ell^{o(m)}$ in both directions,
integers $0\le j=o(m)$ and a fixed $\epsilon>0$ such that
\[
 \Delta=C[m-j]\subset D[m],\qquad
 0\ne a\in(D\cap\Lambda)^\vee,\quad a(\Delta)=0
       \ \Longrightarrow\ \|a\|_\infty>\ell^{\epsilon m}.
\]
Use the adapted coordinates for the norm and values in $\Ql/\Zl$.
These bases are adapted to $D$, with no weight compatibility required.
In particular $\Delta$ is stable. If $D_{\Ql}$ is stable it equals
$C$: maximality gives one inclusion and reduction on elements
killed by $\ell$ gives $\dim D\ge\dim C$.

Suppose stability fails throughout a subsequence. Let $t$ be the
minimum valuation of an entry of the block from $D$ to the quotient
among elements of $\Gamma$, and take $g$ attaining it. Then $D[t]$
is stable. If $t>m$, replace $m$ by $t$ and $\Delta$ by $D[t]$
for the test alone. The row bound then holds with exponent $1/2$
and the basis sizes remain subpower. Thus we may take $t\le m$.
Set
\[
 k=\lceil\ell^{m\nu}\rceil,\qquad
 s=\lceil\tau\log_\ell k\rceil,\qquad
 0<\tau<1/(4n^2),\qquad R=D[t+s].
\]
The orbit of $R$ has size at most $\ell^{n^2s}$. Indeed, for
$t>0$ every translate has a basis mapping under multiplication by
$\ell^s$ to a prescribed basis of $D[t]$, with at most
$\ell^{ns}$ choices per column. For $t=0$ count all frames.
Since $n^2\tau<1/2$, the packets for $R$ and $gR$ meet the
mass condition in Definition~\ref{hyp:W}.

Use a large band with left position $-B$ such that the auxiliary
weight-zero object of single index $p$ is cold throughout
$[-B,-B+1]$. Take $\nu>0$ so small that
$\nu(B+(w+2)/2)<\epsilon/2$, then the right endpoint sufficiently
large that the number $h$ of digits is at least $m$ and $t+s$,
and the band resolves the marker at $(w+2)/2$. Identify the
wire with $Y[h]$ by a common shift, so a subgroup of depth $u$
occupies the bottom $u$ digits. Use two copies throughout.
For the object $X$ of $Y$, and $q$ the quotient by $\Delta$,
test $q|_R$ from hot to $q_!X$.

At the translated packet a coordinate row of the adapted basis
annihilating $D$ carries $gR$ onto the bottom $s$ digits in
each copy: use the row containing an entry of minimum valuation.
It respects the filtration to the auxiliary single-index target,
since $F^{p+1}Y=0$. Its entries in the fixed lattice basis are
$\ell^{o(m)}=k^{o(1)}$. Every source weight is at least two
and the target weight is zero. Thus Lemma~\ref{lem:oddshear}
gives moving norm at most $k^{-1+o(1)}$. The row therefore
defines an arrow and factors through $q$. The tested arrow would
give a surjection from hot onto a cold residue of positive hot
size $2\tau$, which is impossible.

At the original packet use on $D[h]$ the product marker $J$
of weight $w+2$ and index zero in the adapted basis.
Its inclusion into $X$ respects both flags since $F^0Y=Y_\C$.
The basis columns are of size $k^{o(1)}$, and the target
weights are at most $w$. Lemma~\ref{lem:oddshear} gives the
same bound $k^{-1+o(1)}$ on the moving norm as for the row.
Both required shears and inverses are therefore bounded.
The adapted coordinates here specify \emph{only} the columns of
the inclusion and the outgoing row. No change of the entire Hodge
object by a varying adapted basis is needed.

It remains to check that $J/\Delta$ is hot. We include the
entropy argument of \cite[p.~9]{Wang}. On the label group
$A=(\Z/\ell^h)^{2\dim D}$ put $G=\Delta^\perp$. Its nonzero
elements have periodic sup norm greater than $\ell^{m\epsilon}$
by the row bound, using a nonzero row on one copy.
The marker reads boxes of side
$L=k^{B+(w+2)/2+o(1)}$. Thus the separation in $G$ exceeds
$10L$ for large $m$. In $A/G$ choose a maximal $L$-separated
net and partition by nearest center. Lift the centers to $A$,
choosing the section of each cell within $L$ of its lifted
center. Each cell contains a ball of radius $L/3$ and is
contained in one of radius $L$. These balls lift isometrically
at the needed scale. The reading of the cell and the full
$G$-coordinate in this section has fibers of size comparable
to $L^{2\dim D}$, each meeting boundedly many marker boxes.
For the uniform label, the two readings thus have entropies
differing by $O(1)$, and the conditional entropy of the box
given the new reading is $O(1)$. The reverse conditional entropy
is then $O(1)$ as well. The nearest-center cells can have
different cardinalities. Since $A$ is an $\ell$-group, the
unequal-cell estimate of \cite[Eq.~(1), p.~5, and
\emph{Unequal cells on a primary group}, pp.~20--21]{Wang}
applies. The normalized distance is $O((\log k)^{-1/2})$.
Grading in the chosen section is nonexpansive,
and the new reading has hot factor on $G$, which corresponds
to the wire quotient by $\Delta$. This proves the claim.

Now send $R$ into $D[h]/\Delta$ by inclusion followed by
projection. This is an arrow because its target is hot, and
the map from that quotient to $q_!X$ is an arrow by the
filtered inclusion of the marker and the quotient property.
The composite is $q|_R$. Its truth at the original packet and
failure at the translated packet contradict Lemma~\ref{lem:oddtransport}.
This proves stability along the required subsequence, hence
rationality of $C$ and of its annihilator.
\end{proof}

\subsection{The equations of the mixed group}

\begin{proof}[Proof of Theorem~\ref{thm:odd}]
Include the Tate line. Pass to a finite extension giving connected
arithmetic closure $H$. On the product of the general linear
groups of the summands, take the space $P_d$ of polynomials
in all the block entries of total degree at most $d$, with
right translations $(gP)(X)=P(Xg)$. Each row affords the standard
representation on its coefficient columns. Thus $P_d$ embeds by
symmetrization into a sum of positive tensor powers, including
degree zero. It has the corresponding compatible direct-summand
presentation in every realization.

Apply Lemma~\ref{lem:oddorbit} to evaluation at the identity
in $P_d^\vee$. The annihilator of its orbit span is exactly
the degree-$\le d$ equation space of $H$, by density.
In particular the latter space is the extension of a rational
subspace $I_d\subset P_d$. Take $d$ sufficiently large for these
equations to cut out $H$ inside the product of general linear
groups, clearing determinant denominators. If $I_d$ is nonzero,
its top exterior line has stabilizer $H$ after extension to
$\Ql$: preserving the line preserves the space, and evaluation
of the translated equations at the identity gives membership
in $H$. The converse is right invariance of the ideal.
The line lies in a positive tensor construction by alternation.
Lemma~\ref{lem:oddstable} makes it a Hodge line of some type
$(p,p)$. Twisting by $\Q(p)$ gives a Hodge vector fixed by
the joint group with the Tate line. Untwisting shows that
$\MT(V_B)$ preserves the line, giving $\MT(V_B)_{\Ql}\subset H$.
When $I_d=0$ that inclusion is automatic.

Conversely, the joint Mumford--Tate group with the Tate line is
the pointwise stabilizer of Hodge vectors in a finite list of
positive tensor constructions with twists
\cite[Lem.~6.1, p.~17]{OpenAI-ZP}.
Lemma~\ref{lem:oddstable} fixes a basis of each such space on
passing to one further finite extension. Connectedness leaves
$H$ unchanged, so $H\subset\MT(V_B)_{\Ql}$. This argument
tests the equations across all weights together and therefore
retains the action on extensions.
\end{proof}

\begin{corollary}\label{cor:oddNF}
Theorem~\ref{thm:A} holds for every mixed Nori motive over a
number field at every odd prime $\ell$ satisfying $(W_\ell)$.
\end{corollary}
\begin{proof}
By \cite[Lem.~4.1, pp.~7--8]{LL} any such motive is a subquotient
of a finite direct sum of Tate twists of smooth affine top cohomologies.
Apply Theorem~\ref{thm:odd} to their direct sum with the Tate line.
The two connected groups project onto those of the subquotient
by Lemma~\ref{lem:reductions}. No section of a mixed quotient
is needed.
\end{proof}

In particular the number field and list in this corollary
may be chosen after $\ell$. In Section~\ref{mz:sec:fg} they
will be the residue field $k(s)\subset\C$ and the specialized
sum $M_s$ at the point $s$ of Lemma~\ref{mz:lem:hilbert}.

\section{Notation and two elementary facts}\label{mz:sec:conv}

We keep the notation of Section~\ref{sec:intro} and Section~\ref{sec:setup}, and add only abbreviations. We write $M_B=H_B(M)$,
$M_\dR=H_{dR}(M)$, $M_\ell=H_\ell(M)$ and $G_K=\GK$, and $c\colon M_B\otimes\CC\to M_\dR\otimes_K\CC$ and
$\mathrm{comp}_\ell\colon M_B\otimes\QQ_\ell\to M_\ell$ for the comparison isomorphisms of Section~\ref{sec:setup}; both respect $W$, and
$c$ carries $F$ to $F$. We write $T$ for a tensor construction $M^{\otimes a}\otimes(M^\vee)^{\otimes b}\otimes\QQ(n)$ of $M$ and
$\Hdg(T)$ for its space of Hodge classes (\S\ref{ss:MT}). Via $\mathrm{comp}_\ell$ we regard $\rho_\ell\times\chi_\ell$, with $\chi_\ell$
the cyclotomic character, as taking values in $(\GL(M_B)\times\GG_m)(\QQ_\ell)$, and $G_\ell(M)^\circ$ is the identity component of
$G_\ell(M)$. Covered and fully covered primes are as in Section~\ref{sec:intro}. Every statement below at $\ell=2$ is unconditional,
and so is every de Rham statement.

\begin{theorem}[Core, number fields]\label{mz:thm:core}
If $K$ is a number field, then $G_\ell(M)^\circ=\MT(M)\otimes\QQ_\ell$ for every $M\in\MM(K)$ and every covered prime $\ell$.
\end{theorem}
For $\ell=2$ this is Corollary~\ref{cor:two}, from \cite[Theorem~15.3]{OpenAI-ZP} and \cite[Lemma~4.1]{LL}; it is unconditional. For
odd $\ell$ it is Corollary~\ref{cor:oddNF} of Section~\ref{sec:core}, under $(W_\ell)$. Section~\ref{mz:sec:fg} extends the statement to finitely generated $K$. The statements
below are written over a finitely generated field $K$ and use the extended version (Theorem~\ref{thm:A}).

We use two elementary facts repeatedly.
\begin{lemma}\label{mz:lem:inject}
Let $V$ be a graded-polarizable mixed Hodge structure. The projection $\Hdg(V)\to\Hdg(\gr^W_0V)$ is injective. In particular
$\Hdg(V)=0$ when $W_{-1}V=V$.
\end{lemma}
\begin{proof}
A Hodge class is a morphism $\QQ(0)\to V$. Morphisms of mixed Hodge structures are strict for $W$. A morphism from the pure weight-zero
object $\QQ(0)$ whose image lies in $W_{-1}V$ is therefore zero.
\end{proof}

\begin{lemma}\label{mz:lem:invariants}
Let $M\in\MM(K)$ and assume $G_\ell(M)^\circ=\MT(M)\otimes\QQ_\ell$. For every tensor construction $T$ of $M$,
\[
(T_B\otimes\QQ_\ell)^{G_\ell(M)^\circ}=\Hdg(T)\otimes\QQ_\ell .
\]
\end{lemma}
\begin{proof}
The invariants of $\MT(M)$ on $T_B$ form a sub-Hodge structure on which $\MT(M)$ acts trivially. That sub-Hodge structure is therefore a
sum of copies of $\QQ(0)$, i.e.\ it equals $\Hdg(T)$. Taking invariants commutes with the flat extension $\QQ\to\QQ_\ell$.
\end{proof}

\section{Finitely generated fields}\label{mz:sec:fg}

In this section we prove Theorem~\ref{thm:A} for finitely generated $K$: $G_\ell(M)^\circ=\MT(M)\otimes\QQ_\ell$ for every
$M\in\MM(K)$ and every covered prime $\ell$. At $\ell=2$ the proof is unconditional. For odd $\ell$, $(W_\ell)$ enters only
through Theorem~\ref{mz:thm:core} at one closed point; Proposition~\ref{mz:prop:H} uses only $\ell=2$.

The proof combines Theorem~\ref{mz:thm:core} at a well-chosen closed point with three standard tools and one descent statement,
Proposition~\ref{mz:prop:H}.

\subsection{Spreading out}\label{mz:subsec:spread}
Let $k$ be the algebraic closure of $\QQ$ in $K$; it is a number field. Choose a smooth geometrically connected $k$-variety $S$ with
function field $K$. The embedding $K\subset\CC$ is a point $x\in S(\CC)$ that lies on no proper closed subvariety of $S$ defined over
$\overline\QQ$. We call such a point \emph{$\overline\QQ$-generic}.

\emph{Reduction to geometric generators.} We use only \cite[Lemma~4.1, pp.~7--8]{LL}, which is structural; it does not depend on the
hypotheses under which \cite{LL} states its arithmetic results. By that lemma, $M$ is a subquotient of
$M_0=\bigoplus_iH^{r_i}(A_i)(b_i)\oplus\QQ(1)$, with $A_i/K$ smooth affine of dimension $r_i$. By Lemma~\ref{lem:reductions}(2),
Theorem~\ref{thm:A} for $M_0$ implies it for $M$. For Theorem~\ref{thm:B}, Lemma~\ref{lem:absquot} below reduces in the same
way to Hodge classes of objects of the form $M_0$. So in \S\ref{mz:sec:fg} and \S\ref{mz:subsec:absred} we assume $M=M_0$. Then no
morphism of motives has to be spread: everything below is geometric.

After shrinking $S$ and a finite extension of $k$ (which changes neither $G_\ell(M)^\circ$, $\MT(M)$, nor the Betti, de Rham and $\ell$-adic
spaces), each $A_i$ spreads to a smooth affine family $f_i\colon\mathcal A_i\to S$ of relative dimension $r_i$, with a smooth projective relative
compactification and relative simple normal crossings boundary. Let $\mathbb A=\bigoplus_iR^{r_i}f_{i*}\QQ(b_i)$, the ambient generator
sum of Proposition~\ref{mz:prop:H} (called $\mathbb V$ there), and $\mathbb V=\mathbb A\oplus\QQ(1)$. We obtain:
\begin{itemize}
\item an admissible graded-polarizable variation of mixed Hodge structure $\mathbb V$ on $S(\CC)$, of geometric origin, with $\mathbb V_x=M_B$;
\item for each $\ell$, a lisse $\QQ_\ell$-sheaf $\mathbb V_\ell$ on $S$ with weight filtration, whose generic fibre is $M_\ell$, compatible
with $\mathbb V$ under Artin comparison;
\item for each closed point $s\in S$, the object $M_s=\bigoplus_iH^{r_i}(\mathcal A_{i,s})(b_i)\oplus\QQ(1)$ of $\MM(k(s))$, with
$M_{s,B}=\mathbb V_s$ (for an embedding $k(s)\subset\CC$ lying over $s$) and $M_{s,\ell}=\mathbb V_{\ell,\bar s}$.
\end{itemize}
Tensor constructions $\mathbb T$ of $\mathbb V$ are formed in variations and lisse sheaves; they are the setting of
Proposition~\ref{mz:prop:H}. A path $\gamma$ in $S(\CC)$ from $x$ to $s$ identifies $\mathbb V_x$ with $\mathbb V_s$. The induced \'etale
path identifies the $\ell$-adic fibres compatibly with comparison. Through these identifications we compare groups defined at $x$ and at
$s$ inside $\GL(M_B)\times\GG_m$. All shrinkings of $S$ are made before any closed point $s$ is chosen.

Since $G_K\to\pi_1^{\et}(S)$ is surjective, $G_\ell(M)$ is the Zariski closure of the image of $\pi_1^{\et}(S)$. The decomposition
group of a closed point $s$ maps to $G_\ell(M_s)$.

\subsection{Three tools}
\begin{lemma}[Hilbert irreducibility]\label{mz:lem:hilbert}
Write $\rho=\rho_\ell\times\chi_\ell$. For each prime $\ell$ there is a closed point $s\in S$ with $\rho(D_s)=\rho(\pi_1^{\et}(S))$. In
particular $G_\ell(M_s)=G_\ell(M)$.
\end{lemma}
\begin{proof}
After choosing a stable lattice, the image $\Gamma=\rho(\pi_1^{\et}(S))$, which includes the cyclotomic factor, is a closed subgroup
of $\GL_n(\ZZ_\ell)\times\ZZ_\ell^\times\subset\GL_{n+1}(\ZZ_\ell)$. Let $\Gamma_1$ be its intersection with the kernel of reduction
modulo $\ell^2$; it is an open normal pro-$\ell$ subgroup. Since $\GL_{n+1}(\ZZ_\ell)$ has finite rank, $\Gamma_1$ is topologically
finitely generated, so its Frattini subgroup $\Gamma':=\Phi(\Gamma_1)$ is open \cite[Ch.~1, 3, 5]{DDMS}; it is normal in $\Gamma$, being
characteristic in $\Gamma_1$. If $\Delta\subset\Gamma$ is closed and $\Delta\Gamma'=\Gamma$, then $(\Delta\cap\Gamma_1)\Phi(\Gamma_1)=\Gamma_1$,
so $\Delta\cap\Gamma_1=\Gamma_1$ by the Frattini property of pro-$\ell$ groups \cite[Ch.~1]{DDMS}, and then $\Delta=\Gamma$. (Compare
\cite[Lemma~12.1]{Wang}, which treats several primes at once.) So every closed subgroup of $\Gamma$ surjecting onto $\Gamma/\Gamma'$ is all
of $\Gamma$. Let $S_1\to S$ be the finite \'etale Galois cover with group $\Gamma/\Gamma'$. By Noether normalization and generic \'etaleness
in characteristic~$0$ there are a dense open $S^\circ\subset S$, an open $U\subset\mathbb A^d_k$ and a finite \'etale surjective morphism
$\pi\colon S^\circ\to U$. Let $\widetilde S\to U$ be a Galois closure of the finite \'etale cover $S_1\times_SS^\circ\to U$, with group
$\widetilde G\supset H=\Gal(\widetilde S/S^\circ)$. It is connected, but it may contain a constant-field extension of $k$; Hilbert
irreducibility over the number field $k$ applies to the Galois extension $k(\widetilde S)/k(U)$ all the same. It gives $t\in U(k)$
whose fibre in $\widetilde S$ is a single point, so a decomposition group at $t$ is all of $\widetilde G$. For a point of $\widetilde S$
over $t$ with image $s\in S^\circ$, the decomposition group of $s$ is the intersection of this with $H$, i.e.\ all of $H$. Hence
$\rho(D_s)$ surjects onto $\Gamma/\Gamma'$, so $\rho(D_s)=\Gamma$.
\end{proof}

\begin{lemma}[Theorem of the fixed part]\label{mz:lem:fixed}
Let $S'$ be a smooth connected complex variety and $\mathbb V$ a graded-polarizable variation of mixed Hodge structure of geometric
origin on $S'$.
\begin{enumerate}
\item If the local monodromies of $\mathbb V$ at infinity are unipotent, the space $H^0(S',\mathbb V)$ of global flat sections carries a
mixed Hodge structure for which each evaluation map $H^0(S',\mathbb V)\to\mathbb V_t$ is an injective morphism of mixed Hodge structures.
\item In general, a global flat section which is a Hodge class at one point is a Hodge class at every point.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) is the theorem of the fixed part. For a curve base it is \cite[(4.19) Proposition]{SteenbrinkZucker}; the reduction of a smooth
base to curves is \cite[Prop.~4.3.4, proof following (4.3.4.0)]{Katz72}, as recalled in \cite[pp.~10--11]{Andre92}. A variation of
geometric origin is admissible, and with unipotent local monodromies it is good in the sense of \cite{Andre92}.

(2) The local monodromies of a variation of geometric origin are quasi-unipotent. Fix a monodromy-stable lattice
$\mathbb V_\ZZ$ and let $S''\to S'$ be the finite \'etale cover defined by the preimage of $\ker(\GL(\mathbb V_{\ZZ,t})\to\GL(\mathbb
V_{\ZZ,t}/3))$. On $S''$ the local monodromies become unipotent, since an element of $\GL_n(\ZZ)$ that is congruent to $1$ modulo $3$
and has only roots of unity as eigenvalues is unipotent (Serre's lemma). Let $e$ be the section, pulled back to $S''$, and suppose $e_t\in W_0\cap F^0$ at one point $t$. By (1) on
$S''$, evaluation at $t$ is injective and strict for $W$ and $F$, so $e\in W_0\cap F^0$ in $H^0(S'',\mathbb V)$. Evaluation at any
other point is a morphism of mixed Hodge structures and preserves this. Every point of $S'$ lifts to $S''$.
\end{proof}

\subsection{Hodge classes at the specified embedding}\label{ss:nonisol}
Let $S$ be smooth, geometrically connected and quasi-projective over a
number field and let $x\in S(\C)$ be $\overline{\Q}$-generic
in the sense of Section~\ref{mz:subsec:spread}. We compare the Hodge
classes at this specified point with those at a \emph{very general}
point.

\begin{proposition}\label{mz:prop:H}
Let $\mathbb V$ be a sum of twists of the top cohomologies of
smooth affine families defined over the ground field on $S$,
with smooth projective relative
compactifications and relative simple normal crossings boundary.
Let $\mathbb T$ be a subquotient of a tensor construction on
$\mathbb V\oplus\Q(1)$ in variations of rational mixed Hodge
structure. For every Hodge class $h$ in $\mathbb T_x$, every
flat continuation of $h$ is Hodge. On a connected finite
\'etale cover, defined over a finite extension of the ground field,
$h$ extends from a chosen lift of $x$ to a single-valued flat
Hodge section.
\end{proposition}

The statement applies after shrinking in a spread of any fixed
finite diagram of Nori motives. Indeed one can first choose
affine generators over the function field by
\cite[Lem.~4.1, pp.~7--8]{LL}, then spread those finitely many
families and their compactifications and restrict to a common
smooth open. The proof below uses arithmetic comparisons on the
generators and their positive tensor constructions only.

\begin{proof}
We first work with a finite direct sum $\mathbb T$ of nonnegative
tensor powers with twists, allowing products of different summands.
These have integral lattices modulo torsion. We adapt the pure argument in
\cite[Prop.~4.4 and \S5, pp.~7--9]{Hex01938} and
\cite[Lem.~11.1 through Prop.~11.3, pp.~61--62]{Wang}.
The replacement for a norm on a pure fixed part will be the
point case of Corollary~\ref{cor:two}.

\emph{Arithmetic fixation.}
Suppose $\dim S>0$. Clear denominators, and in a local flat
marking use the primitive column $v=(1,h)$ in
$\mathbb U=\Q(0)\oplus\mathbb T$ of rank $n$.
Use a common fixed spreading for the Hodge comparison of the
unit, $\mathbb U$, and a Tate twist of $\mathbb U^\vee$
with nonnegative Hodge indices. Indeed, for a smooth affine
$r$-fold $Y$ the dual of $H^r(Y)$ is $H_c^r(Y)(r)$.
Here $H_c^r(Y)=H^r(\overline Y,D)$ for the compactification
with boundary $D$. For a simple normal crossings boundary we
first pull the pair back along an affine-space bundle over
$\overline Y$ with affine total space. Then use simultaneous
suspension for the components of the pulled-back divisor and
affine hyperplane restriction as in \cite[Prop.~3.1]{House119}
and \cite[Lem.~4.1]{LL}, over the geometric function field.
The maps of pairs and reset projectors are compatible in the
Betti, de Rham and dyadic realizations.
The finite diagram spreads after a finite extension and shrinking.
The comparison maps are those of the geometric constructions,
so this gives the compatible presentations required in
\cite[\S8.1, pp.~42--45]{OpenAI-M}. Choose the fixed lattice
and level modulo four on the same spread. A finite \'etale cover
with a chosen lift does not change the analytic germ at $x$.

Apply \cite[\S\S4.1--4.2, Lem.~4.2, pp.~21--24]{OpenAI-M}
starting with a regular coordinate of transcendental value at $x$.
We recall the precise inputs, writing $k$ for the integer
measurement scale. Along a sequence $k\to\infty$ there is a
lifted component over a number field with a fine sheet mapping
into the marked neighborhood within $\exp(-\omega(k))$ of
$x$, where $\omega(k)/k\to\infty$. Write $\Gamma_k$ for the
image of its arithmetic fundamental group in the dyadic lattice
in this marking. An orbit of finite instructions of size $d$
gives a connected finite \'etale cover of degree $d$. The return
lemma supplies a closed point with packets for the prescribed
translates on that sheet. The least packet mass $\delta$ and the
height $H$ of its image in the fixed affine coordinates satisfy
\[
 (1+H+\log k)/\delta\ \le\ d k^{\alpha_0}
 \quad\text{for some fixed }\alpha_0<1 .
\]
Here and below the image $\Gamma_k$ is taken before this last
varying cover. Auxiliary field extensions take all lifts of a
packet, preserving its mass.

Choose $\alpha_0<\alpha<1$, $0<2n\varepsilon<\alpha-\alpha_0$
and $s=\lfloor\varepsilon\log_2 k\rfloor$. If along a subsequence
some translate differs from $v$ at valuation at most $s$, obtain
one at valuation exactly $s$ by repeated squaring. Indeed
$(g^2-1)v=2(1+2C)(g-1)v$ for $g=1+4C$.
Mark $v\bmod 2^{2s}$ and use the packets for the original and
translated columns. Since $d\le 2^{2ns}$, the mass hypothesis
(5.4) of \cite[p.~33]{OpenAI-M} holds with $\alpha$, taking
$\max(7/10,(1+\alpha)/2)<\beta_-<\beta_+<1$.

By \cite[Thms.~5.2(2)--(3), 5.5, pp.~30, 34]{OpenAI-M}
we can transport the arrow test for the column from the unit
to $\mathbb U$ on the digit band $[-s,s)$, with endpoints
$\pm s\log 2/\log k$ in the units of \cite[\S5]{OpenAI-M}.
The target size and the size after joining the image of the
column are determined by this same mark and compared at the
same selections. At either selection both flags can be
replaced by their values at $x$. In the flat marking their
distance is $O(\exp(-\omega(k)))$ by local holomorphicity.
The original column respects both flags there and has weight
at most zero, so is an arrow at both selections. Consequently
the difference of the transported and original arrows at the
second selection has column $2^s w$ with $w$ primitive. On
each real copy it induces the injection
\[
  2^{-s}\Z_2/\Z_2\ \longrightarrow\ \Lambda_2/2^s\Lambda_2,
       \qquad 2^{-s}u\longmapsto u w .
\]
The dyadic standard profile in \cite[Thm.~5.5, p.~34]{OpenAI-M}
applies to the unit and to the mixed target $\mathbb U$.
See also \cite[\S12.6, Prop.~12.10, p.~97]{OpenAI-ZP}
for the profile on a subquotient of a seed. By the dyadic
grading and arrow rules of \cite[\S5.1]{OpenAI-M}, the
displayed injection on the two copies is an arrow from a
hot upper half of size $2\varepsilon$ into a cold lower
half of size zero. This is impossible. The argument uses
only the prime two. Running the limiting comparison
on any putative bad subsequence gives this contradiction, so
$\Gamma_k v\subset v+2^s\Lambda_2$ eventually, for the fixed
dyadic lattice $\Lambda_2$.

Set $A_k=\langle\Gamma_k v\rangle_{\Z_2}$ and let $B_k$
be its saturation in $\Lambda_2$.
The actual orbit estimate \cite[Thm.~6.1, p.~35]{OpenAI-M}
applies to this fixed integral vector on the lifted components.
This is why we included the dual twist. The markings of the
two sheets agree by continuation in the chosen chart.
Since $v$ is primitive and $A_k\subset\Z_2v+2^sB_k$,
\[
 2^{s(\operatorname{rank} B_k-1)}
 \le [B_k:A_k]\le k^{o(1)}.
\]
Thus $B_k$ has rank one eventually. Every translate has first
coordinate one, so $\Gamma_k$ fixes $v$.

\emph{Algebraic points converging to the marked point.}
Use the return lemma for the trivial cover of the lifted
component. Let $u_k$ be the resulting closed point upstairs,
with the embedding of $L_k=\kappa(u_k)$ placing it on the
fine sheet, and let $b_k$ be its image in the fixed spread.
Pull the fiber at $b_k$ back to $L_k$. Its Galois action over
$L_k$ factors through $\Gamma_k$ by the map from the arithmetic
fundamental group of $\operatorname{Spec} L_k$ to that of the
lifted component. We need no such assertion for the possibly
larger Galois group over $\kappa(b_k)$. By Betti--\'etale
comparison in the sheet marking, the fixed dyadic vector is
the realization of the very same column continued from $x$.
Apply Corollary~\ref{cor:two} to the generators with the Tate
line over $L_k$. Further finite extension neither changes this
complex fiber nor loses fixation. The continued rational vector
is therefore Hodge. Projecting to $S$ gives algebraic points
converging to $x$ on which the \emph{same local flat vector}
$h$ is Hodge.

\emph{The marked Hodge germ.}
We use the last argument of \cite[proof of Prop.~3.1, p.~6]{LL}.
Pass to an affine open over $\overline{\Q}$ containing $x$.
The locus of integral Hodge classes on the sheet through $(x,h)$
is locally a closed analytic subspace of the base. Our variations
are admissible and graded-polarizable. By
\cite[Thm.~1 and Cor.~2, p.~1]{BPS}, on a smooth projective
compactification each component extends to a finite proper
analytic space. Its image is algebraic by Chow's theorem and
has the same dimension. In particular, if the marked germ
has less than full dimension, its finitely many local branches
are contained in a finite union of proper closed complex
algebraic subsets of the base, by taking the images of the
irreducible components through $(x,h)$.

Take a nonzero regular function vanishing on this union.
Write it as $\sum_j a_j f_j$ with $f_j$ regular over
$\overline{\Q}$ and the $a_j\in\C$ linearly independent over
$\overline{\Q}$. At all sufficiently late points of the
algebraic sequence each $f_j$ must vanish, hence also at $x$
by continuity. Genericity forces every $f_j$ to be zero, a
contradiction. Thus the marked germ fills the smooth base germ.
Analytic continuation on the universal cover preserves
the condition $h\in F^0$ by the identity theorem, and $W_0$ is
flat. The zero-dimensional base case is immediate.

\emph{Subquotients and finite orbits.}
In any transported frame the joint Mumford--Tate group of
$\mathbb V$ and the Tate line at another point is now contained in its group at
$x$, by the positive tensor detectors of
\cite[Lem.~6.1, p.~17]{OpenAI-ZP}. The assertion passes to any
$\mathbb T$ in the statement: its defining subspaces are flat
sub-Hodge structures and the point groups on the subquotient
are the images of the corresponding groups on the generators.
In particular we have not lifted a Hodge vector through a
mixed quotient. At $x$ the monodromy translates of an integral
Hodge vector project to integral Hodge classes of the same
polarization norm in $\Gr^W_0$. This set is finite by positive
definiteness on type $(0,0)$. Projection is injective on Hodge
vectors by strictness and the absence of Hodge vectors in
$W_{-1}$. Here use the induced saturated lattice on the
subquotient, and a flat graded polarization.
The orbit is therefore finite. Its stabilizer defines
a finite \'etale cover, which descends after a finite extension
by invariance of geometric finite \'etale covers under
algebraically closed extension in characteristic zero.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A}}
Fix a covered prime $\ell$ and choose $s$ as in Lemma~\ref{mz:lem:hilbert}. Write $G=G_\ell(M)$, so that $G^\circ=G_\ell(M_s)^\circ=\MT(M_s)\otimes\QQ_\ell$ by
Theorem~\ref{mz:thm:core}.

\emph{Step 1: $\MT(M_s)\subset\MT(M)$.} Let $T$ be a tensor construction and $h\in\Hdg(\mathbb T_x)$. By
Proposition~\ref{mz:prop:H}, $h$ extends to a global flat section on a finite cover $S'$ which is Hodge everywhere, in particular at a point
$s'$ over $s$. Hence $\MT(M_s)$ fixes $h$ (transported along the path). Since $\MT(M)$ is the pointwise stabilizer of all the spaces
$\Hdg(\mathbb T_x)$ by (MT3), $\MT(M_s)\subset\MT(M)$.

\emph{Step 2: $\MT(M)\subset\MT(M_s)$.} Let $h\in\Hdg(\mathbb T_s)$. By Theorem~\ref{mz:thm:core} and Lemma~\ref{mz:lem:invariants},
$h\otimes1$ is fixed by $G_\ell(M_s)^\circ=G^\circ$. The group $G^\circ$ contains the identity component of the geometric monodromy group (the latter is
normal in $G$ and connected after a finite cover), so $h$ is invariant under a finite-index subgroup of $\pi_1(S(\CC),s)$. Thus $h$ extends
to a global flat section on a finite \'etale cover. It is Hodge at $s$, so by Lemma~\ref{mz:lem:fixed}(2) it is Hodge everywhere, in particular at
$x$. Hence $\MT(M)$ fixes $h$. As $\MT(M_s)$ is the pointwise stabilizer of the spaces $\Hdg(\mathbb T_s)$, $\MT(M)\subset\MT(M_s)$.

\emph{Conclusion.} $G_\ell(M)^\circ=\MT(M_s)\otimes\QQ_\ell=\MT(M)\otimes\QQ_\ell$. \qed

\begin{remark}
The proof shows that every closed point that is Hilbertian for one covered prime $\ell$ (for instance $\ell=2$) is Hodge-generic. Only
Proposition~\ref{mz:prop:H} uses information near the transcendental point $x$.
\end{remark}

\begin{remark}
At $\ell=2$ Lemma~\ref{mz:lem:hilbert} can be skipped. The spread $\mathbb V$ is a path-geometric system: its summands are
generators \cite[Def.~6.7]{OpenAI-ZP} and the unit is an anchor \cite[Def.~6.5]{OpenAI-ZP}. Pass to a connected finite \'etale cover of
$S$ trivializing the lattice modulo $4$, and to a finite extension of $k$ for the arithmetic level \cite[\S6.1 and p.~134]{OpenAI-ZP};
neither step changes the generic Mumford--Tate group or the identity component of the Zariski closure of the arithmetic image. Then
\cite[Theorem~15.3, p.~136]{OpenAI-ZP} applies; it holds ``on any smooth irreducible base of definition''. Applied to $\mathbb V$ on
$S$, it identifies $G_2(M)^\circ$, the identity component of the Zariski closure of the image of
$\pi_1^{\et}(S)$, with the generic Mumford--Tate group of $\mathbb V$ over $\QQ_2$. That group equals $\MT(M)$ because $x$ is
Hodge-generic, which is Proposition~\ref{mz:prop:H} together with Lemma~\ref{mz:lem:fixed}(2). The Hilbert route is needed only at odd
$\ell$, where $(W_\ell)$ is a statement over number fields.
\end{remark}

\section{Absolute Hodge classes for mixed motives}\label{mz:sec:abs}

For $\sigma\in\Aut(\CC)$ and $M\in\MM(K)$, let $M^\sigma\in\MM(\sigma K)$ be the conjugate motive. There is a canonical
$\sigma$-semilinear isomorphism $\sigma_\dR\colon M_\dR\otimes_K\CC\to M^\sigma_\dR\otimes_{\sigma K}\CC$, and a canonical
$\QQ_\ell$-linear isomorphism $\sigma_{\et}\colon M_\ell\to M^\sigma_\ell$ (transport of structure along
$\sigma\colon\overline K\to\overline{\sigma K}$; it is $\ZZ_\ell$-linear on integral lattices).

In this section we prove Theorem~\ref{thm:B} in the following precise form. Let $K\subset\CC$ be finitely generated, $M\in\MM(K)$, $T$ a
tensor construction of $M$, and $h\in\Hdg(T)$. For every $\sigma\in\Aut(\CC)$ there is a unique $h^\sigma\in\Hdg(T^\sigma)$ such that
\begin{align*}
\text{(dR)}\quad & c(h^\sigma)=\sigma_\dR\bigl(c(h)\bigr),\\
\text{(\'et)}\quad & \mathrm{comp}_\ell(h^\sigma)=\sigma_{\et}\bigl(\mathrm{comp}_\ell(h)\bigr)\quad\text{for every fully covered prime }\ell .
\end{align*}
In particular (dR) and (\'et) at $\ell=2$ hold unconditionally.

\emph{Order of proof.} We first treat number fields. Part (\'et) follows from Theorem~\ref{mz:thm:core}, the pure theorems and
Lemma~\ref{mz:lem:inject} (\S\ref{mz:subsec:abset}); the class $h^\sigma$ is produced at $\ell=2$, and odd primes only enter to check
(\'et) there. Part (dR) then follows from the two-embedding method of \cite{House121},
with one computation redone for mixed objects (\S\ref{mz:subsec:absdR}). Finally Proposition~\ref{mz:prop:H} reduces finitely generated
$K$ to number fields (\S\ref{mz:subsec:absred}). Theorems~\ref{thm:A} and~\ref{mz:thm:full} are not used, and
Proposition~\ref{mz:prop:H} does not use absolute Hodge classes. There is no circularity.

\emph{Uniqueness.} A class $h^\sigma$ as in (dR) is determined by $c(h^\sigma)$, because $c$ is injective. A class as in (\'et) is determined
by $\mathrm{comp}_\ell(h^\sigma)$, because $\mathrm{comp}_\ell$ is injective. So uniqueness holds for (dR) and for (\'et) separately.

\subsection{The graded part}\label{mz:subsec:absgr}
\begin{lemma}\label{mz:lem:gr}
Let $N$ be a subquotient of $\gr^W_wT$ for some $T\in\langle M\rangle$. Then $N$ is isomorphic in $\MM(K)$ to a direct summand of a
finite sum of objects $H^i(Y)(j)$ with $Y/K$ smooth projective. In particular, when $K$ is a number field (the only case used, in
Proposition~\ref{mz:prop:abset}), Hodge classes of $\gr^W_0T$ satisfy (dR) and (\'et) at
$\ell=2$ by \cite[Theorem~1.1]{House121} (see also \cite[Theorem~A]{Hex01938}, whose de Rham and $\ell=2$ statements use the dyadic
inputs alone, p.~2), and (\'et) at odd $\ell$ under $(P_\ell)$, which is the \'etale clause of \cite[Thm.~A]{Hex01938} at $\ell$
(Definition~\ref{hyp:P}).
\end{lemma}
\begin{proof}
The weight filtration of $\MM(K)$ is \cite[Thm.~10.2.5]{HMS} (due to Arapura). For the geometric generators $H^n(X,Y)$ its graded
pieces are kernels of morphisms between Grothendieck motives \cite[Cor.~10.2.6]{HMS}; every object is a subquotient of tensor
constructions on these generators, so by exactness of $\gr^W$ all graded pieces are pure. By the weight spectral sequence of a normal-crossings compactification of the pairs presenting $T$
\cite[Thm.~6.3.5]{Arapura}, $\gr^W_wT$ is a subquotient of a sum of $H^i(Y)(j)$ with $Y$ smooth projective. Let $B\subset A\subset H$ be the
corresponding subobjects, and $Q$ the Lefschetz polarization of $H$. It is a morphism of motives: the Lefschetz operator is one, its
inverse on the relevant degrees is one because Betti realization is faithful, exact and conservative, so the primitive decomposition is
motivic. The restriction of $Q$ to $B$ is nondegenerate, because $B_B$ is a sub-Hodge structure of a polarized one. Hence
$A=B\oplus(A\cap B^{\perp_Q})$. The map $B\oplus(A\cap B^{\perp_Q})\to A$ is a morphism of Nori motives that is an isomorphism after Betti
realization, so it is an isomorphism. Therefore $A/B\simeq A\cap B^{\perp_Q}$, which is a summand of $H$ by the same argument. (This is also a consequence of
\cite[Thm.~10.2.7(2)]{HMS}: pure Nori motives form a semisimple abelian category.) A Hodge class of a motivic direct summand $eH$ is
absolute Hodge in $eH$, since the projector $e$ commutes with $c$, $\mathrm{comp}_\ell$, $\sigma_\dR$
and $\sigma_\et$.
\end{proof}

\subsection{\texorpdfstring{Number fields: the \'etale part at $\ell=2$, and at odd $\ell$ under $(W_\ell)$ and $(P_\ell)$}{Number fields: the etale part at l=2, and at odd l under (W\_l) and (P\_l)}}\label{mz:subsec:abset}
\begin{proposition}\label{mz:prop:abset}
Let $K$ be a number field, $T$ a tensor construction of $M\in\MM(K)$, $h\in\Hdg(T)$ and $\sigma\in\Aut(\CC)$. There is a unique
$w\in\Hdg(T^\sigma)$ such that $\mathrm{comp}_2(w)=\sigma_{\et}\mathrm{comp}_2(h)$. It satisfies
$\mathrm{comp}_\ell(w)=\sigma_{\et}\mathrm{comp}_\ell(h)$ for every fully covered prime $\ell$.
\end{proposition}
\begin{proof}
Fix a fully covered prime $\ell$ and put $u_\ell=\sigma_{\et}\mathrm{comp}_\ell(h)$.
\begin{enumerate}
\item By Theorem~\ref{mz:thm:core} and Lemma~\ref{mz:lem:invariants}, $\mathrm{comp}_\ell(h)$ is fixed by $G_\ell(M)^\circ$, hence by
$G_{K'}$ for a finite extension $K'/K$. By transport of structure $u_\ell$ is fixed by $G_{\sigma K'}$, which is open in $G_{\sigma K}$.
Since $\sigma K$ is a number field, Theorem~\ref{mz:thm:core} and Lemma~\ref{mz:lem:invariants} for $M^\sigma$ give
$u_\ell\in\mathrm{comp}_\ell\bigl(\Hdg(T^\sigma)\otimes\QQ_\ell\bigr)$.
\item The weight filtration is motivic, so $\sigma_{\et}$ respects $W$. Let $\bar h\in\Hdg(\gr^W_0T)$ be the image of $h$. The image of
$u_\ell$ in $\gr^W_0$ is $\sigma_{\et}\mathrm{comp}_\ell(\bar h)$. By Lemma~\ref{mz:lem:gr} (at $\ell=2$ unconditionally, at odd $\ell$ under
$(P_\ell)$) this equals $\mathrm{comp}_\ell(\bar h^\sigma)$ for a rational class $\bar h^\sigma\in\Hdg(\gr^W_0T^\sigma)$ that
also satisfies (dR). Since $c$ is injective, $\bar h^\sigma$ does not depend on $\ell$.
\item Let $\pi\colon\Hdg(T^\sigma)\to\Hdg(\gr^W_0T^\sigma)$ be the projection. It is injective by Lemma~\ref{mz:lem:inject}. By (1)
and (2), $\bar h^\sigma$ lies in $\pi(\Hdg(T^\sigma))\otimes\QQ_\ell$. A rational vector lying in $A\otimes\QQ_\ell$, for a rational subspace
$A$, lies in $A$. Hence $\bar h^\sigma=\pi(w)$ for a unique $w\in\Hdg(T^\sigma)$. By (1), $u_\ell=\mathrm{comp}_\ell(w')$ for some
$w'\in\Hdg(T^\sigma)\otimes\QQ_\ell$ with $\pi(w')=\bar h^\sigma=\pi(w)$, so $w'=w$ by injectivity of $\pi\otimes\QQ_\ell$.
\end{enumerate}
Thus $\mathrm{comp}_\ell(w)=u_\ell$ for every fully covered $\ell$, with $w$ independent of $\ell$. Uniqueness holds because $\mathrm{comp}_\ell$ is
injective.
\end{proof}

\subsection{Number fields: the de Rham part}\label{mz:subsec:absdR}
Let $K$ be a number field, $h\in\Hdg(T)$, $\sigma\in\Aut(\CC)$, and let $w\in\Hdg(T^\sigma)$ be the class of
Proposition~\ref{mz:prop:abset}. We show $c(w)=\sigma_\dR c(h)$. Together with Proposition~\ref{mz:prop:abset}, this proves
Theorem~\ref{thm:B} over number fields, with $h^\sigma=w$.

\emph{Complex conjugation.} By Lemma~\ref{lem:absquot} we may take $T=\bigoplus_iH^{r_i}(A_i)(j_i)$ with $A_i/K$ smooth affine. Let
$c_\infty$ be complex conjugation, and $F_\infty\colon A^{c_\infty}(\CC)\to A(\CC)$ the antiholomorphic diffeomorphism induced by
$A^{c_\infty}\to A$ over $\operatorname{Spec} c_\infty$. Pullback $F_\infty^*\colon H^m(A(\CC),\QQ)\to H^m(A^{c_\infty}(\CC),\QQ)$ respects $W$ (it
extends to good compactifications) and carries $F$ to $\overline F$. A rational class in $W_0\cap F^0$ also lies in $\overline F^0$, so
$F_\infty^*$ carries Hodge classes of $H^m(A)$ to Hodge classes of $H^m(A^{c_\infty})$. On $\QQ(n)=(2\pi i)^n\QQ$ put the sign
$(-1)^n$, so that $h^{c_\infty}:=(-1)^nF_\infty^*h$ on $H^m(A)(n)$ is a Hodge class. (dR): computing $H_\dR(A/\CC)$ by smooth forms, the
semilinear map $c_{\infty,\dR}$ sends a form $\omega$ to $\overline{F_\infty^*\omega}$; a class $(2\pi i)^n\eta_0$ with $\eta_0$ real closed
goes to $(-2\pi i)^nF_\infty^*\eta_0$, which represents $c(h^{c_\infty})$. (\'et): the morphism $A^{c_\infty}\to A$ induces $F_\infty^*$ on
$H^m(-,\ZZ/\ell^k)$ and acts on $\mu_{\ell^k}(\CC)$ by $\zeta\mapsto\zeta^{-1}$, giving the same sign $(-1)^n$ on $\ZZ_\ell(n)$; pass to the
limit over $k$. This is the computation of \cite[Prop.~2.2, App.~C]{House121}, written there for smooth projective varieties and
$\ell=2$; it uses neither properness nor $\ell=2$. By uniqueness the resulting class is $w$. Both (dR) and (\'et) are compatible with
composition in $\sigma$, and either $\sigma$ or $c_\infty\circ\sigma$ fixes $i$. So we may assume $\sigma(i)=i$.

\emph{Embeddings fixing $i$.} Both sides of the claim are $\QQ$-linear in $h$, since $w$ depends linearly on $h$ by uniqueness. Enlarge
$K$ to a finite Galois extension $F$ of $\QQ$ containing $K(i)$, and put $\iota_1=\mathrm{id}$, $\iota_2=\sigma|_F$. Choose Betti lattices of $T$ and $T^\sigma$ whose $2$-adic completions are carried by $\mathrm{comp}_2$ onto
one and the same stable \'etale lattice (paired lattices, as in \cite[pp.~13--14 and App.~B.4]{House121}). Choose a positive integer $N$
such that $v:=Nh$ and $v':=Nw$ are integral in these lattices. By Proposition~\ref{mz:prop:abset} at
$\ell=2$, $\mathrm{comp}_2(v')=\sigma_{\et}\mathrm{comp}_2(v)$, so $v'$ is the dyadic transport $\tau_2(v)$ of \cite[\S4]{House121}. Put
$u=c(v)$. By the sentence closing \cite[\S15.4, p.~140]{OpenAI-ZP}, ``a Hodge vector at an ordinary algebraic point has algebraic de
Rham coordinates'', so $u$ has algebraic coordinates. Enlarge $F$ finitely so that $u\in T_\dR(F)$ and $G_F$ fixes
$\mathrm{comp}_2(v)$ (Theorem~\ref{mz:thm:core} and Lemma~\ref{mz:lem:invariants}), and further for the paired flags and the level. The
graph columns $(v,1)$ and $(v',1)$ are primitive because of the unit coordinate, and $\mathrm{comp}_2\oplus\mathrm{id}$ carries both to
$(\mathrm{comp}_2(v),1)$ in the common \'etale space of $T_{\overline\QQ}$, in which $\sigma_{\et}$ becomes the identity
\cite[\S4]{House121}. So their saturated lattices define the same $\Gal(\overline\QQ/F)$-invariant saturated subgroup of the common
dyadic wire. This is the common test that \cite[Theorem~3.2]{House121} compares.

\cite[Theorem~5.2]{House121} is stated for pure $V$. We run its proof with $T$ in place of $V$. The proof has four inputs.
\begin{enumerate}
\item Algebraicity of $u$, by the sentence closing \cite[\S15.4, p.~140]{OpenAI-ZP}; it follows Theorem~15.5 there and is stated in
ordinary mathematics, for path-geometric systems. These include $T$ directly: by
\cite[Lemma~4.1]{LL}, $T$ is a subquotient of a sum of objects $H^r(U)(b)$ with $U$ smooth affine of dimension $r$; each is a generator
in the sense of \cite[Def.~6.7]{OpenAI-ZP}, and the unit is an anchor \cite[Def.~6.5]{OpenAI-ZP}. This gives the path-geometric
presentation over a point.
\item The two-embedding comparison \cite[Theorem~3.2]{House121}, for fixed diagrams in the paired category of
\cite[App.~A.1]{House121}. Its generators are the groups $H^m(U)(j)$ of smooth affine $U$, so it contains $T\oplus\QQ(0)$ and
$T^\sigma\oplus\QQ(0)$. The seeds of \cite[Def.~10.7]{OpenAI-ZP} used there are pure, but they serve only as measurement backgrounds; the
measured diagrams may be mixed: dyadic profiles of mixed targets are standard by \cite[Thm.~5.5]{OpenAI-M} and
\cite[Prop.~12.10, p.~97]{OpenAI-ZP}, and mixed affine subquotients belong to the paired category \cite[App.~A.1]{House121}.
\item Paired flag generation \cite[Prop.~5.1]{House121}, stated for every object of the paired category.
\item The graph-line residue computation. This is the only place where purity is used, and we redo it now.
\end{enumerate}

\emph{The graph line for mixed $T$.} Work in $T\oplus\QQ(0)$ at $\iota_1$ and in $T^\sigma\oplus\QQ(0)$ at $\iota_2$. The active flag on
$T_\dR\oplus F$ has $P^0$ everything, $P^1=F\cdot(u,1)$ and $P^2=0$. By \cite[Prop.~5.1]{House121} one finite diagram generates it at both
embeddings. Under comparison its step one is $\CC\cdot(v,1)$ at $\iota_1$ and $\CC\cdot(c^{-1}(\sigma u),1)$ at $\iota_2$. The dormant
flag is the Hodge filtration. Put $L_1=\QQ(v,1)$ and $L_2=\QQ(v',1)$, with $\Lambda_{L_1}=\ZZ(v,1)$ and $\Lambda_{L_2}=\ZZ(v',1)$.
\begin{itemize}
\item \emph{Gauge.} Use the $k$-gauge \cite[(10.3), p.~64]{OpenAI-ZP}, $\|\sum_ms_mv_m\|_k^2=\sum_mk^m\|v_m\|_{\mathrm{Hdg}}^2$, where
$s_m$ is the lift of $\gr^W_m$ given by the real splitting. That splitting is functorial \cite[p.~64]{OpenAI-ZP}. The vector $(v,1)$ is the
image of $1$ under a morphism $\QQ(0)\to T\oplus\QQ(0)$ of mixed Hodge structures, so it lies in $s_0(\gr^W_0)$, and
$\|(v,1)\|_k=\|(\bar v,1)\|_{\mathrm{Hdg}}$ for every $k$. The same holds for $(v',1)$. So both covolumes are independent of the scale,
exactly as in the pure case, and $\log\mathrm{covol}(\Lambda_{L_j})/\log k=o(1)$.
\item \emph{Seed calls and packet mass.} As in \cite[App.~B.4(2)]{House121}, the paired active-flag diagram for $T\oplus\QQ(0)$ uses
finitely many seed calls of height and depth $O(1)$, and the packet mass is the constant $1/[F':\QQ]$. The objects $T$ and $T^\sigma$ enter
only through the fixed finite diagram of generators, so nothing here depends on purity.
\item \emph{Frames.} Each primitive graph column extends to an integral basis, so the basis change putting $L_j$ in coordinate position
has fixed norm and inverse norm. Frames adapted to $L_j$ and the dormant Hodge flag can be chosen polynomially conditioned in the $k$-gauge, since
$L_j$ is a sub-Hodge structure of type $(0,0)$ \cite[\S10.7]{OpenAI-ZP}. One can choose a frame adapted to $L_j$ and the active flag with norm and inverse norm $O(1)$,
measured as in \cite[Prop.~11.2]{OpenAI-ZP} in lattice coordinates: either $L_j$ lies in the active step, or it meets it at a fixed
positive angle (next item). This is what \cite[Prop.~11.2(iii), p.~75]{OpenAI-ZP}
requires; the frames for the two flags may differ.
\item \emph{Indices.} Both lines lie in $F^0$ and meet $F^1$ trivially, because of the unit coordinate, so the dormant index is $0$ on both.
The active index is $1$ on $L_1$. On $L_2$ it is $\mathbf 1_{c(v')=\sigma u}$, by comparing last coordinates in
$\CC\cdot(c^{-1}(\sigma u),1)$. If $c(v')\ne\sigma u$, then $d=c^{-1}(\sigma u)-v'$ is a fixed nonzero vector. Distances of flags in
\cite[Prop.~11.2, p.~75]{OpenAI-ZP} are measured in lattice coordinates, which do not depend on $k$. There $L_2$ and
$\CC\cdot(c^{-1}(\sigma u),1)$ are two fixed distinct lines, so the angle between them is fixed and positive, as in the pure case. Hence
the active frame bound holds, and the active index on $L_2$ is $0$, as at $-z$ in the proof of \cite[Theorem~15.5, p.~140]{OpenAI-ZP}.
\item \emph{Sizes.} For a common band with upper endpoint $R$ and multiplicity one, \cite[(11.4)]{OpenAI-ZP} gives the residue sizes
$2R+2\eta_1$ at $\iota_1$ and $2R+2\eta_2\cdot\mathbf 1_{c(v')=\sigma u}$ at $\iota_2$. They agree by \cite[Theorem~3.2]{House121}, and
$\eta_1\ge1-\mathrm{st}\,\beta>0$. Hence $c(v')=\sigma u$. No equality $\eta_1=\eta_2$ is assumed in advance.
\end{itemize}
Dividing by $N$ gives $c(w)=\sigma_\dR c(h)$. Both lines lie in $W_0$ and meet $W_{-1}$ trivially, so by the gauge computation above no
weight correction enters (11.4); their induced jumps are those of the auxiliary paired flag. Nothing in this subsection uses
Section~\ref{sec:core}.

\subsection{Finitely generated fields}\label{mz:subsec:absred}
Let $K$ be finitely generated. We first reduce to geometric objects, by the following lemma.

\begin{lemma}[Passage to subquotients]\label{lem:absquot}
To prove Theorem~\ref{thm:B} it suffices to treat Hodge vectors
in finite sums of Tate twists of the top cohomology of smooth
affine varieties over $K$.
\end{lemma}
\begin{proof}
These sums are closed under tensor products by affine vanishing
and K\"unneth. Thus the assertion for their vectors gives it
for vectors in their exterior powers with arbitrary twists by
the rational alternating projector. Given the motive carrying
the vector in Theorem~\ref{thm:B}, write it as $A/B$ with
$B\subset A\subset V$ in $\MM(K)$ and $V$ such a sum, using
\cite[Lem.~4.1]{LL}. Set $d=\dim H_B(B)$. The line $\det H_B(B)$
has type $(p,p)$ for some $p$. Fix a nonzero rational vector
$b$ of $\det H_B(B)(p)$, hence a Hodge vector.

Exterior multiplication gives a canonical injection
\[
 j:\det(B)(p)\otimes(A/B)\ \longrightarrow\
        (\textstyle\bigwedge^{d+1} V)(p),\qquad
        b\otimes h\longmapsto b\wedge\widetilde h .
\]
Indeed the formula is independent of the lift $\widetilde h$
to $A$, and extension of a basis of $B$ to one of $V$ proves
injectivity. This construction uses only the inclusion and
quotient maps and alternation, so it respects all comparisons.
For a Hodge vector $h$ both $b$ and $z=j(b\otimes h)$ are
Hodge vectors in the indicated twisted exterior powers of $V$.
No Hodge lift of $h$ has been chosen.

By hypothesis the conjugates $b^\sigma,z^\sigma$ are rational
Hodge vectors with all the required comparisons. The de Rham
comparison places $b^\sigma$ in the conjugate twisted determinant
line and $z^\sigma$ in the image of $j^\sigma$. Membership in
these rational subspaces can be tested after complexification.
Since $b^\sigma$ spans its line, there is a unique rational
$h^\sigma$ with $j^\sigma(b^\sigma\otimes h^\sigma)=z^\sigma$.
The injection $j^\sigma(b^\sigma\otimes-)$ is a morphism of
mixed Hodge structures, so strictness makes $h^\sigma$ Hodge.
Applying injectivity in de Rham and in each \'etale realization
gives precisely the two asserted comparisons for $h^\sigma$.
\end{proof}

So we may assume $T=\bigoplus_iH^{r_i}(A_i)(j_i)$ with $A_i/K$ smooth affine of dimension $r_i$. Spread $T$ and $h$ as in
\S\ref{mz:subsec:spread}, with $x$ $\overline\QQ$-generic; the spread $\mathbb T$ is a sum of twisted top cohomologies of smooth affine
families, and all comparisons below are those of these families.
\begin{enumerate}
\item By Proposition~\ref{mz:prop:H}, after a finite \'etale cover $S'$ defined over a number field $E$, $h$ is a global flat section
$\tilde h$ of $\mathbb T$ on $S'(\CC)$ which is Hodge at every point.
\item The de Rham counterpart $c(\tilde h)$ is a global horizontal section of the Gauss--Manin connection $(\mathcal T_\dR,\nabla)$ on
$S'_\CC$. The families have smooth projective relative compactifications with relative normal crossings boundary
(\S\ref{mz:subsec:spread}), which is the situation of \cite[II, Prop.~6.14]{Deligne70}; so that connection has regular singularities
\cite[II, Thm.~7.9]{Deligne70}, so this analytic horizontal section is algebraic
\cite[II, Thm.~5.9]{Deligne70}.
\item Fix a closed point $s'\in S'(\overline\QQ)$. The global horizontal sections over $\CC$ are $\CC$-combinations of those defined
over $\overline\QQ$, and evaluation at $s'$ is injective. The value $c(\tilde h)_{s'}=c(h_{s'})$ has algebraic coordinates. Indeed, for
$\sigma\in\Aut(\CC/\overline\QQ)$ we have $T_{s'}^\sigma=T_{s'}$ and $\sigma_{\et}=\mathrm{id}$, so $h_{s'}^\sigma=h_{s'}$ by
uniqueness in the number-field case of (\'et); then (dR) gives $\sigma_\dR c(h_{s'})=c(h_{s'})$. (Alternatively use
the sentence closing \cite[\S15.4, p.~140]{OpenAI-ZP}.) Hence $c(\tilde h)$ is defined over $\overline\QQ$.
\item Let $\sigma\in\Aut(\CC)$. Then $\sigma_\dR c(\tilde h)$ is a global horizontal section on $S'^\sigma$. Its value at $\sigma(s')$
is $\sigma_\dR c(h_{s'})=c(h_{s'}^\sigma)$, by the number-field case at $s'$. Under comparison it corresponds to a global flat section $g$ of
$\mathbb T^\sigma$ on $S'^\sigma(\CC)$. That section is rational at $\sigma(s')$, hence rational everywhere, and Hodge at $\sigma(s')$,
hence Hodge everywhere by Lemma~\ref{mz:lem:fixed}(2).
\item Put $h^\sigma=g_{\sigma(x)}$. It is a Hodge class of $T^\sigma$ with $c(h^\sigma)=\sigma_\dR c(h)$. This is (dR).
\item For (\'et), fix a fully covered prime $\ell$. The section $\mathrm{comp}_\ell(\tilde h)$ is a global section of the lisse sheaf $\mathbb T_\ell$ on
$S'_{\overline\QQ}$, and $\sigma_{\et}\mathrm{comp}_\ell(\tilde h)$ is a global section of $\mathbb T^\sigma_\ell$ on $S'^\sigma_{\overline\QQ}$.
So is $\mathrm{comp}_\ell(g)$. The two agree at $\sigma(s')$ by the number-field case, hence everywhere, as $S'^\sigma$ is connected. At
$\sigma(x)$ this reads $\sigma_{\et}\mathrm{comp}_\ell(h)=\mathrm{comp}_\ell(h^\sigma)$. This proves Theorem~\ref{thm:B}. \qed
\end{enumerate}

\begin{remark}
For $\sigma\in\Aut(\CC/K)$, Theorem~\ref{thm:B} gives an action of $G_K$ on $\Hdg(T)$ that is compatible with the $\ell$-adic action on
$\Hdg(T)\otimes\QQ_\ell$ for every fully covered $\ell$. This is what Theorem~\ref{mz:thm:full} uses on the Galois side.
\end{remark}

\section{The full Galois group and its components}\label{mz:sec:full}

\begin{theorem}[Refinement of Corollary~\ref{cor:full}]\label{mz:thm:full}
Let $K\subset\CC$ be finitely generated and $M\in\MM(K)$. There is an algebraic subgroup $G(M)\subset\GL(M_B)\times\GG_m$
defined over $\QQ$ with the following properties.
\begin{enumerate}
\item $G(M)^\circ=\MT(M)$, and $G_\ell(M)=G(M)\otimes\QQ_\ell$ for every fully covered prime $\ell$, in particular for $\ell=2$.
\item Let $K_M\subset\overline K$ be the field generated over $K$ by the de Rham coordinates $c(h)$ of all Hodge classes $h$ in all tensor
constructions of $M$. Then $K_M/K$ is finite Galois, and $\pi_0G(M)\simeq\Gal(K_M/K)$. For a finite extension
$K'\subset\overline K$ of $K$ one has $\pi_0G_\ell(M_{K'})\simeq\Gal(K'K_M/K')$. For an arbitrary field $K\subset K'\subset\overline K$, if
$G_\ell(M_{K'})$ is connected then $K'\supset K_M$. Thus $K_M$ is the smallest field between $K$ and $\overline K$ over which $G_\ell(M)$
becomes connected, for every fully covered $\ell$. The group $G(M)$, the field $K_M$ and
$\pi_0G(M)\simeq\Gal(K_M/K)$ are unconditional.
\item For fully covered $\ell$, restriction to the graded pieces induces $\pi_0G_\ell(M)\simeq\pi_0G_\ell(\gr^WM)$; and
$K_M=K_{\gr^WM}$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: a finite detecting list.} By Noetherianity there are finitely many tensor constructions $T_1,\dots,T_m$ such that
$\MT(M)$ is the pointwise stabilizer of $C_j:=\Hdg(T_j)$, $1\le j\le m$, by (MT3).

\emph{Step 2: the Galois action on Hodge classes.} Let $T$ be a tensor construction of $M$. By Theorem~\ref{thm:B} (absolute
Hodge classes), each $h\in\Hdg(T)$ and each $\sigma\in\Aut(\CC/K)$ give a Hodge class $h^\sigma\in\Hdg(T)$ with
$c(h^\sigma)=\sigma_\dR c(h)$ and $\mathrm{comp}_\ell(h^\sigma)=\sigma_{\et}\mathrm{comp}_\ell(h)$ for every fully covered $\ell$. Here
$T^\sigma=T$ because
$\sigma$ fixes $K$. Uniqueness in Theorem~\ref{thm:B} makes $h\mapsto h^\sigma$ a $\QQ$-linear left action of $\Aut(\CC/K)$ on
$\Hdg(T)$. If $\sigma$ fixes $\overline K$, then $\sigma_{\et}$ is the identity on $\ell$-adic cohomology over $\overline K$, so
$h^\sigma=h$, and therefore $\sigma_\dR c(h)=c(h)$. This shows $c(h)\in T_\dR\otimes_K\overline K$, and the action factors through
$G_K$. For $\tau\in G_K$ the operator $\tau_{\et}$ is $\rho_\ell(\tau)$. In the rest of this step we take $\ell=2$, so everything
here is unconditional; Step~4 uses (\'et) at the given fully covered $\ell$.

Let $L\subset\overline K$ be the field generated over $K$ by the de Rham coordinates of the finitely many spaces $C_j$. It is a finite
extension of $K$. We claim $L=K_M$. Let $\tau\in G_L$ and $h\in C_j$. Then $c(h^\tau)=\tau c(h)=c(h)$, so $h^\tau=h$ and $\rho_2(\tau)$
fixes $\mathrm{comp}_2(h)$. Thus $\rho_2(\tau)$ lies in the pointwise stabilizer of the spaces $C_j\otimes\QQ_2$, which is
$\MT(M)(\QQ_2)$ by Step~1. Hence $\rho_2(\tau)$ fixes $\mathrm{comp}_2(h')$ for every Hodge class $h'$ of every tensor
construction. Uniqueness gives $h'^\tau=h'$, so $\tau c(h')=c(h'^\tau)=c(h')$. All de Rham coordinates of all Hodge classes therefore lie
in $L$, and $K_M=L$. The extension $K_M/K$ is Galois because $G_K$ permutes the set of these coordinates, by $\tau c(h)=c(h^\tau)$.
Write $\varphi\colon\Gal(K_M/K)\to\prod_j\GL(C_j)$ for the action on the finite list. It is injective: an element acting trivially fixes
the coordinates of the $C_j$, which generate $K_M=L$.

\emph{Step 3: definition of $G(M)$.} Let $G(M)$ be the closed subscheme of $\GL(M_B)\times\GG_m$ consisting of those $g$
with $g(C_j)=C_j$ for all $j$ and $(g|_{C_j})_j\in\varphi(\Gal(K_M/K))$. It is defined over $\QQ$, it is a group, and it is a finite
union of cosets of the pointwise stabilizer, which is $\MT(M)$.

\emph{Step 4: comparison.} For $\tau\in G_K$, Step~2 shows that $\rho_\ell(\tau)$ maps $C_j\otimes\QQ_\ell$ to itself and acts there by
$\varphi(\tau|_{K_M})$. Hence $\rho_\ell(G_K)\subset G(M)(\QQ_\ell)$ and $G_\ell(M)\subset G(M)_{\QQ_\ell}$. Every coset of
$\MT(M)_{\QQ_\ell}$ in $G(M)_{\QQ_\ell}$ contains some $\rho_\ell(\tau)$, since every element of $\Gal(K_M/K)$ lifts to $G_K$.
Moreover $G_\ell(M)\supset G_\ell(M)^\circ=\MT(M)_{\QQ_\ell}$ by Theorem~\ref{thm:A}. Therefore $G_\ell(M)=G(M)_{\QQ_\ell}$. The
identity component is $\MT(M)$, and $\pi_0\simeq\Gal(K_M/K)$, where $G_K\to\pi_0$ is restriction to $K_M$.

Let $K\subset K'\subset\overline K$. If $K'/K$ is finite, then $G_{K'}$ is open in $G_K$. So $G_\ell(M_{K'})$ has the same identity
component, and it consists of the cosets met by $\rho_\ell(G_{K'})$. These are indexed by the image of $G_{K'}$ in $\Gal(K_M/K)$, which is
$\Gal(K_M/K_M\cap K')\simeq\Gal(K'K_M/K')$. For arbitrary $K'$, suppose $G_\ell(M_{K'})$ is connected. Then it lies in
$G_\ell(M)^\circ=\MT(M)_{\QQ_\ell}$, so $\varphi(\tau|_{K_M})=1$ for every $\tau\in G_{K'}$. By injectivity of $\varphi$, $G_{K'}$ fixes $K_M$,
i.e.\ $K'\supset K_M$. This proves (2).

\emph{Step 5: graded pieces.} The surjection $G_\ell(M)\to G_\ell(\gr^WM)$ has kernel inside the unipotent radical of the stabilizer of $W$.
The kernel is therefore unipotent, hence connected in characteristic zero, so the surjection induces an isomorphism on $\pi_0$. The
composite $G_K\to\pi_0G_\ell(M)\to\pi_0G_\ell(\gr^WM)$ is the natural map for $\gr^WM$. By (2) the kernels of $G_K\to\pi_0G_\ell(M)$ and
$G_K\to\pi_0G_\ell(\gr^WM)$ are $G_{K_M}$ and $G_{K_{\gr^WM}}$. Since the second map of the composite is an isomorphism, these kernels
coincide, so $K_M=K_{\gr^WM}$.
\end{proof}

\begin{remark}
Item (3) shows that the component group of a mixed motive is that of its semisimplification. The mixed statement contains no new
arithmetic information on components. All new content is in the identity component, i.e.\ in the unipotent radical.

The component formula in (2) is stated for finite $K'/K$ only. For infinite algebraic extensions new components can appear. For example,
take $M=\QQ(1)$ over $K=\QQ$ and $K'=\overline\QQ\cap\mathbb R$. Then $K_M=\QQ\subset K'$, but $G_{K'}$ has order two and its image under
the cyclotomic character is $\{\pm1\}$, so $G_\ell(M_{K'})$ is not connected.
\end{remark}

\begin{corollary}[Relations among periods]\label{mz:cor:periods}
Let $K$ be a number field, $M\in\MM(K)$ and $M^+=M\oplus\QQ(1)$. Choose a $\QQ$-basis of $M_B$, a $K$-basis of $M_\dR$, and
generators of $\QQ(1)_B$ and $\QQ(1)_\dR$. Let $P^+\in\Isom(M^+_B\otimes\CC,M^+_\dR\otimes_K\CC)$ be the matrix of $c$. Zariski
closures are taken in these isomorphism schemes, viewed as $K$-varieties, and not in the affine space of all matrices. It is block diagonal,
with the period matrix $P$ of $M$ and the period $\varpi\in K^\times(2\pi i)^{\pm1}$ of $\QQ(1)$ as blocks. Then the Zariski closure of $P^+$
over $K$ is $P^+\cdot G(M)_\CC$, where $G(M)\subset\GL(M_B)\times\GG_m$ acts blockwise. Consequently the Zariski closure of
$P$ over $K$ in $\Isom(M_B\otimes\CC,M_\dR\otimes_K\CC)$ is $P\cdot G'(M)_\CC$, where $G'(M)$ is the image of $G(M)$ in $\GL(M_B)$. In particular every
polynomial with coefficients in $K$ that vanishes at $P$ vanishes on $P\cdot G'(M)(\CC)$.
\end{corollary}
This corollary rests on \cite[Theorem~5.2(4)]{House119}, a statement about the $\overline\QQ$-period torsor. No other result of
this paper depends on it.
\begin{proof}
We use one elementary fact twice. Let $f$ be a morphism of varieties over a field $k_0\subset\CC$, let $Z$ be the Zariski closure over
$k_0$ of a point $z$, and suppose $f(Z)$ is closed. Then $f(Z)$ is the Zariski closure over $k_0$ of $f(z)$. Indeed $f(Z)$ is closed,
defined over $k_0$ and contains $f(z)$, and conversely $f^{-1}$ of that closure is closed over $k_0$ and contains $z$.

\emph{Over $\overline\QQ$.} We use \cite[Theorem~1.5(2) and Theorem~5.2(4), p.~20]{House119} in exactly the following form: for a
pair $(X,Y)$ of separated schemes of finite type over $\overline\QQ$, with $H=H^*(X,Y)\oplus\QQ(1)$, the Zariski closure over
$\overline\QQ$ of the comparison point $P_H$ in the isomorphism scheme of $H$ is the torsor $P_H\cdot\MT(H)_\CC$ (after extension of
scalars to $\CC$). It says nothing about the Nori motivic group. The motive $M$ is a subquotient of a finite sum of objects
$H^{n_i}(X_i,Y_i)(j_i)$ for pairs over $K$. Put $X=\bigsqcup_iX_i$ and $Y=\bigsqcup_iY_i$, base changed to $\overline\QQ$. Then $M^+$ is
a subquotient of a tensor construction on $H$, cut out by morphisms of motives; the Tate block of $H$ supplies the twists. The period matrix of the subquotient is obtained from $P_H$ by
a morphism defined over $K$ on the incidence locus of isomorphisms respecting the subobjects that define the subquotient. That locus is
closed, contains the torsor, and the morphism is equivariant for the surjection $\MT(H)\to\MT(M^+)$. The image of the torsor is the coset
$P^+\cdot\MT(M^+)_\CC$, which is closed. By the elementary fact, the Zariski closure of $P^+$ over $\overline\QQ$ is
$P^+\cdot\MT(M)_\CC$, because $\MT(M^+)=\MT(M)$ inside $\GL(M_B)\times\GG_m$. Equivalently, it is the torsor
$Z=\{p:\ p(h)=c(h)\ \text{for all}\ h\in C_j,\ \text{all } j\}$, with the $C_j$ of Theorem~\ref{mz:thm:full}, Step~1. Its equations have
coefficients in $K_M$.

\emph{Over $K$.} The Zariski closure over $K$ is the union of the $\Gal(\overline\QQ/K)$-conjugates of $Z$. For $\tau\in\Gal(\overline\QQ/K)$
the conjugate is $\tau Z=\{p:\ p(h)=\tau(c(h))\}=\{p:\ p(h)=c(h^\tau)\}$, by Step~2 of Theorem~\ref{mz:thm:full}. Choose
$g\in G(M)(\CC)$ with $g|_{C_j}=\varphi(\tau|_{K_M})$ for all $j$. Then $P^+g\in\tau Z$, so $\tau Z=P^+g\cdot\MT(M)_\CC$. The union
over $\tau$ is $P^+\cdot G(M)_\CC$.

\emph{Projection.} The projection to the first block is defined over $K$. It maps $P^+\cdot G(M)_\CC$ onto
$P\cdot G'(M)_\CC$, a finite union of cosets of the closed subgroup $G'(M)^\circ$, hence closed. The elementary fact gives the
second statement.
\end{proof}

\section{Abel--Jacobi maps: the Hodge and \texorpdfstring{$\ell$}{l}-adic kernels agree}\label{mz:sec:aj}

Let $X/K$ be smooth and projective, and let $r\ge1$. For a codimension-$r$ cycle $Z$ on $X$ whose class in
$H^{2r}(X_\CC,\ZZ(r))$ vanishes, Griffiths' Abel--Jacobi invariant $\mathrm{AJ}_\CC(Z)$ lies in the intermediate Jacobian
$J^r(X_\CC)=T_\CC/(F^0T_\CC+T)$, where $T=H^{2r-1}(X_\CC,\ZZ(r))/\mathrm{tors}$. Jannsen's continuous \'etale Abel--Jacobi map
\cite[\S6]{Jannsen88} takes values in $H^1(G_K,H^{2r-1}(X_{\overline K},\ZZ_\ell(r)))$, which includes the torsion part; $H^1$ of that
torsion part can be nonzero. We follow the convention of \cite[pp.~5, 7]{Charles}, who works modulo torsion: we push the map out to the
torsion-free quotient
\[
T_\ell=H^{2r-1}(X_{\overline K},\ZZ_\ell(r))/\mathrm{tors},
\]
and write $\mathrm{AJ}_\ell(Z)\in H^1(G_K,T_\ell)$ for the result \cite[\S2]{Charles}. All $\ell$-adic statements below refer to this
convention. Both maps are additive. For a list $\underline Z=(Z_1,\dots,Z_s)$ of such cycles we write
$\mathrm{AJ}_\CC\colon\ZZ^s\to J^r(X_\CC)$ and $\mathrm{AJ}_\ell\colon\ZZ_\ell^s\to H^1(G_K,T_\ell)$ for the induced maps on coefficient
vectors.

We prove Corollary~\ref{cor:AJ}: for every list $\underline Z$ as above and every covered prime $\ell$ (in particular $\ell=2$,
unconditionally),
\begin{equation}\label{mz:eq:ajkernel}
\ker\bigl(\mathrm{AJ}_\ell\colon\ZZ_\ell^s\to H^1(G_K,T_\ell)\bigr)=\ker\bigl(\mathrm{AJ}_\CC\colon\ZZ^s\to J^r(X_\CC)\bigr)\otimes\ZZ_\ell .
\end{equation}

\begin{corollary}\label{mz:cor:aj}
In the situation of Corollary~\ref{cor:AJ}, let $Z=\sum n_iZ_i$ with $n\in\ZZ^s$, and let $\ell$ be a covered prime, for instance
$\ell=2$.
\begin{enumerate}
\item $\mathrm{AJ}_\ell(Z)=0$ if and only if $\mathrm{AJ}_\CC(Z)$ is torsion of order prime to $\ell$.
\item If every prime is covered, then $\mathrm{AJ}_\CC(Z)=0$ if and only if $\mathrm{AJ}_\ell(Z)=0$ for every prime $\ell$.
\item $\mathrm{AJ}_\CC(Z)$ has infinite order if and only if $\mathrm{AJ}_\ell(Z)$ has infinite order. With $\ell=2$ this is
unconditional.
\item The images of $\ZZ^s$ under $\mathrm{AJ}_\CC$ and of $\ZZ_\ell^s$ under $\mathrm{AJ}_\ell$ have the same rank.
\end{enumerate}
\end{corollary}
For divisors and zero-cycles these comparisons reduce to Kummer theory on Picard and Albanese varieties. \cite[pp.~3--4]{Charles}
treats variational cases under restrictions on fixed parts, and recalls the case of algebraically trivial cycles in
\cite[Remark~2, p.~19]{Charles}.

\begin{proof}[Proof of Corollary~\ref{mz:cor:aj}]
Put $\Lambda=\ker\mathrm{AJ}_\CC\subset\ZZ^s$. Inside $\ZZ_\ell^s$ we have $(\Lambda\otimes\ZZ_\ell)\cap\ZZ^s=\{n:\ mn\in\Lambda$ for some
$m$ prime to $\ell\}$, which gives (1). Then (2) follows because the intersection over all $\ell$ of these localizations is $\Lambda$, as
$\ZZ^s/\Lambda$ is finitely generated. Next, $\mathrm{AJ}_\ell(n)$ is torsion iff $n\in(\Lambda\otimes\QQ_\ell)\cap\ZZ^s=(\Lambda\otimes\QQ)\cap\ZZ^s$,
iff $\mathrm{AJ}_\CC(n)$ is torsion. This is (3). Finally (4) holds because both ranks equal $s-\operatorname{rank}\Lambda$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:AJ}]
\emph{Step 1: the extension.} Let $Y=\bigcup_i|Z_i|$ and $U=X\setminus Y$; $Y$ has pure codimension $r$. Consider the localization sequence,
in integral Betti cohomology (mixed Hodge structures) and in $\ell$-adic cohomology over $\overline K$ ($G_K$-modules),
\[
H^{2r-1}_Y(X)\to H^{2r-1}(X)\to H^{2r-1}(U)\to H^{2r}_Y(X)\to H^{2r}(X).
\]
\emph{Semi-purity and purity.} We use, in integral Betti cohomology: for a closed subset $Y'\subset X$ of codimension at least $c$,
$H^j_{Y'}(X,\ZZ)=0$ for $j<2c$, and $H^{2c}_{Y'}(X,\ZZ)(c)$ is free on the classes of the components of codimension exactly $c$, as a
mixed Hodge structure of type $(0,0)$. This follows by induction on $\dim Y'$ (working componentwise on $X$). It is immediate for $Y'=\emptyset$. If
every component of $Y'$ has codimension $c'>c$, the assertion for $c'$ gives $H^j_{Y'}(X)=0$ for $j<2c'$, hence for $j\le 2c$, which
is the assertion for $c$. So we may assume that some component has codimension exactly $c$. Let $Z'\subset Y'$ be the
union of the singular locus and the components of codimension at least $c+1$; then $\dim Z'<\dim Y'$ and $Z'$ has codimension at least
$c+1$. By induction $H^j_{Z'}(X)=0$ for $j\le 2c+1$, so the
localization sequence identifies $H^j_{Y'}(X)$ with $H^j_{Y'\setminus Z'}(X\setminus Z')$ for $j\le 2c$. The latter is a smooth closed
embedding of pure codimension $c$, so the integral Thom isomorphism gives $0$ for $j<2c$ and $H^0(Y'\setminus Z')$ for $j=2c$, after the
twist $(c)$; the Thom isomorphism is an isomorphism of mixed Hodge structures. Apply this with $Y'=Y$ and $c=r$. The same statements
with $\ZZ/\ell^n$ coefficients follow from the Artin comparison with finite coefficients, which respects supports; the identification of
the generators with the cycle classes of the components is \cite[Cycle, 2.2.6--2.2.10]{SGA4half}. All these groups are finite, so they pass to the limit over $n$ and
hold with $\ZZ_\ell$ coefficients. The group $G_K$ permutes the geometric components. Let
$Y_1,\dots,Y_t$ be the irreducible components of $Y$ over $K$. Their fundamental classes (sums over geometric components) are $G_K$-fixed.
Write $Z_i=\sum_k a_{ik}Y_k$. The column map
$\alpha\colon\ZZ^s\to H^{2r}_Y(X)(r)$, $e_i\mapsto\sum_ka_{ik}[Y_k]$, lands in
$N:=\ker\bigl(H^{2r}_Y(X)(r)\to H^{2r}(X)(r)\bigr)$, because each $Z_i$ is homologous to zero. Pull back the sequence
$0\to H^{2r-1}(X)(r)\to H^{2r-1}(U)(r)\to N\to0$ along $\alpha$, and push out along $H^{2r-1}(X)(r)\to T$. (The sequences printed in
\cite[pp.~7, 9]{Charles} end with ``$\to0$'' after the support term; in general the last term must be the kernel $N$, as here.) This gives an extension
\begin{equation}\label{mz:eq:ext}
0\to T\to E\xrightarrow{\ \pi\ }\ZZ^s\to0
\end{equation}
of integral mixed Hodge structures. Its class does not depend on the choice of $Y$: for $Y\subset Y'$ the localization sequences are
compatible, the column map for $Y'$ is that for $Y$ followed by $H^{2r}_Y\to H^{2r}_{Y'}$, and the pulled-back extensions coincide by
functoriality. The same operations give an extension $0\to T_\ell\to E_\ell\to\ZZ_\ell^s\to0$ of continuous
$G_K$-modules, and the Artin comparison identifies it with \eqref{mz:eq:ext}$\otimes\ZZ_\ell$. Both $E$ and $E_\ell$ are free of finite
rank. The extension with supports is written out integrally in \cite[\S7.1, p.~1266]{Chida} (\'etale) and \cite[\S4.2]{Nekovar}
(Betti, Griffiths). We do not need $E_\QQ$ to be a Nori motive. Put $V=H^{2r-1}(U)(r)\oplus\QQ(0)^s$, a Nori motive over $K$. Rationally
$E_\QQ=\{(u,n)\in V_B:\ \partial u=\alpha(n)\}$ is a sub-mixed Hodge structure of $V_B$, and $E_\ell\otimes_{\ZZ_\ell}\QQ_\ell$ is the
corresponding $G_K$-stable subspace of $V_\ell$; they match under comparison.

\emph{Step 2: the two kernels as images of invariants.} The connecting map of \eqref{mz:eq:ext},
\[
\ZZ^s\longrightarrow\Ext^1_{\mathrm{MHS}_\ZZ}(\ZZ(0),T)=J^r(X_\CC),
\]
is $\mathrm{AJ}_\CC$ up to sign. This integral identification is \cite[Lemma~9.2]{Jannsen90}; its proof refers to
\cite[Thm.~7.11]{EsnaultViehweg} and \cite[Lemma~1.22]{JannsenDH} for agreement with Griffiths' integration definition. It is also stated in
\cite[Prop.~9, p.~9]{Charles}. An integral class $n$ lies in its kernel iff the pullback extension splits, i.e.\ iff
$n=\pi(e)$ for some $e\in E$ which is a Hodge class. Hence $\ker\mathrm{AJ}_\CC=\pi(L)$ with $L:=\Hdg(E_\QQ)\cap E$. On the $\ell$-adic
side, Jannsen's continuous \'etale Abel--Jacobi map \cite[\S6]{Jannsen88} takes values in $H^1(G_K,H^{2r-1}(X_{\overline K},\ZZ_\ell(r)))$;
as said at the start of this section, we push it out to the torsion-free quotient $T_\ell$. With this convention the
connecting map $\ZZ_\ell^s=H^0(G_K,\ZZ_\ell^s)\to H^1(G_K,T_\ell)$ is $\mathrm{AJ}_\ell$ up to sign, by \cite[Lemma~9.4]{Jannsen90}, whose
proof uses \cite[Lemma~9.5 and \S9.6]{Jannsen90}; it is also stated in \cite[Prop.~7, p.~7]{Charles}. (Equivalently, one may define
$\mathrm{AJ}_\ell$ as this extension class.) By exactness of continuous cohomology for this sequence of finite free $\ZZ_\ell$-modules,
$\ker\mathrm{AJ}_\ell=\pi(E_\ell^{G_K})$.

\emph{Step 3: Galois invariants are Hodge.} Put $G=G_\ell(V)$. By Theorem~\ref{thm:A}, $G^\circ=\MT(V)\otimes\QQ_\ell$. The group
$\MT(V)$ preserves the sub-Hodge structure $E_\QQ$, and a vector of $E_\QQ$ is a Hodge class of $E_\QQ$ iff it is one of $V_B$. Hence
$V_0:=(E\otimes\QQ_\ell)^{G^\circ}=\Hdg(E_\QQ)\otimes\QQ_\ell$. Since $G^\circ$ is normal in $G$ and $E\otimes\QQ_\ell$ is $G_K$-stable, the
group $G_K$ preserves $V_0$. Conversely every $G_K$-invariant vector of $E\otimes\QQ_\ell$ is fixed by $G\supset G^\circ$, so lies in $V_0$. The projection
$\pi\colon V_0\to\QQ_\ell^s$ is injective, because its kernel lies in $\Hdg(T_\QQ)\otimes\QQ_\ell=0$ by Lemma~\ref{mz:lem:inject} ($T$ has
weight $-1$). The projection is also $G_K$-equivariant, and $G_K$ acts trivially on $\QQ_\ell^s$. Hence $G_K$ acts trivially on $V_0$, and
$(E\otimes\QQ_\ell)^{G_K}=V_0$. No geometric connectedness of $X$ and no Nori structure on $E_\QQ$ were used.

\emph{Step 4: integrality.} Thus $E_\ell^{G_K}=(\Hdg(E_\QQ)\otimes\QQ_\ell)\cap(E\otimes\ZZ_\ell)$. The lattice $L$ is saturated in $E$, so a
basis of $L$ extends to a basis of $E$. In such a basis a vector of $E\otimes\ZZ_\ell$ lies in $L\otimes\QQ_\ell$ iff its remaining coordinates
vanish. Hence $E_\ell^{G_K}=L\otimes\ZZ_\ell$, and
$\ker\mathrm{AJ}_\ell=\pi(L\otimes\ZZ_\ell)=\pi(L)\otimes\ZZ_\ell=\ker\mathrm{AJ}_\CC\otimes\ZZ_\ell$, by flatness of $\ZZ\to\ZZ_\ell$.
\end{proof}

\begin{remark}
Only the connected statement (Theorem~\ref{thm:A}) for the single mixed motive $V$ enters, and Step~3 shows that no finite
extension of $K$ is needed. The unipotent radical is essential. The pure theorem only identifies the images of $\MT(E_\QQ)$ and
$G_\ell(E_\QQ)^\circ$ on $\gr^WE_\QQ=T_\QQ\oplus\QQ(0)^s$, and these images do not see the extension class. Step~3 uses the equality of the
groups on $E_\QQ$ itself, including their unipotent radicals.
\end{remark}

\medskip\noindent{\small Page and theorem locators refer to the versions listed; for \cite{Deligne82}, \cite{Arapura},
\cite{Jossen14}, \cite{BPS} and \cite{Nekovar} they refer to the author or arXiv versions.}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}

\bibitem{Andre92} Y.~Andr\'e, \emph{Mumford--Tate groups of mixed Hodge structures and the theorem of the fixed part},
  Compositio Math.\ \textbf{82} (1992), 1--24.
\bibitem{Deligne82} P.~Deligne (notes by J.~S.~Milne), \emph{Hodge cycles on abelian varieties}, in: Hodge cycles, motives, and
  Shimura varieties, LNM 900, Springer, 1982, 9--100.
\bibitem{HMS} A.~Huber and S.~M\"uller-Stach, \emph{Periods and Nori motives}, Ergebnisse 65, Springer, 2017.
\bibitem{Jossen14} P.~Jossen, \emph{On the Mumford--Tate conjecture for $1$-motives}, Invent.\ Math.\ \textbf{195} (2014), 393--439.
\bibitem{Charles} F.~Charles, \emph{On the zero locus of normal functions and the \'etale Abel--Jacobi map}, Int.\ Math.\ Res.\
  Not.\ IMRN (2010), doi:10.1093/imrn/rnp184.
\bibitem{Hex01938} \emph{Absolute Hodge classes and the Mumford--Tate conjecture: a common argument for smooth projective
  cohomology}, anonymous research draft dated 13 December 2026, posted as hexagon:2612.01938v1.
\bibitem{OpenAI-ZP} OpenAI, \emph{Effective Zilber--Pink for mixed Shimura varieties}, preprint, 11 December 2026,
  \url{https://github.com/openai/math}
\bibitem{OpenAI-M} OpenAI, \emph{Monodromy and algebraic relations among periods}, preprint dated 9 December 2026 (released
  11 December 2026).
\bibitem{OpenAI-ATG} OpenAI, \emph{Arithmetic tensor geometry}, preprint dated 9 December 2026 (released 11 December 2026).
\bibitem{OpenAI-ADC} OpenAI, \emph{Adelic comparison for tensors and Hodge filtrations}, preprint dated 9 December 2026
  (released 11 December 2026).
\bibitem{Wang} H.~Wang, \emph{Mumford--Tate comparison and arithmetic monodromy}, preprint v3, 15 December 2026,
  \url{https://github.com/whyqqe/odd-prime-comparison}
\bibitem{LL} C.~D.~Long and A.-A.~Le Blanc, \emph{A relative Grothendieck--Andr\'e period theorem for arbitrary mixed Nori
  motives}, hexagon:2612.01663v1, December 2026.
\bibitem{House119} D.~Goel, \emph{Kontsevich and Zagier's (2001) Problem~1 solved: all algebraic relations among periods are
  decidable}, hexagon:2612.01785v1, 13 December 2026.
\bibitem{House121} D.~Goel, \emph{Deligne's absolute Hodge conjecture holds for all smooth projective complex varieties},
  hexagon:2612.01812v2, 15 December 2026.
\bibitem{BPS} P.~Brosnan, G.~Pearlstein and C.~Schnell, \emph{The locus of Hodge classes in an admissible variation of mixed
  Hodge structure}, C.\ R.\ Math.\ Acad.\ Sci.\ Paris \textbf{348} (2010), 657--660.
\bibitem{SGA4half} P.~Deligne, \emph{Cohomologie \'etale} (SGA~4$\frac12$), LNM 569, Springer, 1977.
\bibitem{SteenbrinkZucker} J.~Steenbrink and S.~Zucker, \emph{Variation of mixed Hodge structure.~I}, Invent.\ Math.\ \textbf{80}
  (1985), 489--542.
\bibitem{Deligne74} P.~Deligne, \emph{La conjecture de Weil.~I}, Publ.\ Math.\ IH\'ES \textbf{43} (1974), 273--307.
\bibitem{Deligne70} P.~Deligne, \emph{\'Equations diff\'erentielles \`a points singuliers r\'eguliers}, LNM 163, Springer, 1970.
\bibitem{Arapura} D.~Arapura, \emph{An abelian category of motivic sheaves}, Adv.\ Math.\ \textbf{233} (2013), 135--195.
\bibitem{Jannsen88} U.~Jannsen, \emph{Continuous \'etale cohomology}, Math.\ Ann.\ \textbf{280} (1988), 207--245.
\bibitem{Chida} M.~Chida, \emph{Selmer groups and central values of $L$-functions for modular forms}, Ann.\ Inst.\ Fourier
(Grenoble) \textbf{67} (2017), no.~3, 1231--1276.
\bibitem{Nekovar} J.~Nekov\'a\v{r}, \emph{Beilinson's conjectures}, in: Motives (Seattle, WA, 1991), Proc.\ Sympos.\ Pure Math.\
\textbf{55}, Part~1, Amer.\ Math.\ Soc., 1994, 537--570.
\bibitem{Jannsen90} U.~Jannsen, \emph{Mixed motives and algebraic K-theory}, Lecture Notes in Math.\ 1400, Springer, 1990.
\bibitem{EsnaultViehweg} H.~Esnault and E.~Viehweg, \emph{Deligne--Beilinson cohomology}, in: Beilinson's conjectures on special values
of $L$-functions, Perspect.\ Math.\ 4, Academic Press, 1988, 43--91.
\bibitem{JannsenDH} U.~Jannsen, \emph{Deligne homology, Hodge-$\mathcal D$-conjecture, and motives}, in: Beilinson's conjectures on
special values of $L$-functions, Perspect.\ Math.\ 4, Academic Press, 1988, 305--372.
\bibitem{Katz72} N.~M.~Katz, \emph{Algebraic solutions of differential equations ($p$-curvature and the Hodge filtration)}, Invent.\
Math.\ \textbf{18} (1972), 1--118.
\bibitem{DDMS} J.~D.~Dixon, M.~P.~F.~du~Sautoy, A.~Mann and D.~Segal, \emph{Analytic pro-$p$ groups}, 2nd ed., Cambridge Stud.\ Adv.\
Math.\ 61, Cambridge Univ.\ Press, 1999.
\end{thebibliography}
\end{document}